\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\IfFileExists{lmodern.sty}{\usepackage{lmodern}}{}
\usepackage[letterpaper,margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem,setspace}
\usepackage[hidelinks,pdftitle={A proof of Vu's conjecture},pdfauthor={Peter Bradshaw and Abhishek Methuku}]{hyperref}
\usepackage[foot]{amsaddr}
\setlist[enumerate]{leftmargin=*,itemsep=.25em,topsep=.4em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{regularitylemma}{Two-color regularity lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\cT}{\mathcal T}
\newcommand{\cE}{\mathcal E}
\allowdisplaybreaks
\title{A proof of Vu's conjecture}
\author[Peter Bradshaw]{Peter Bradshaw$^\star$}
\address{$^\star$Department of Mathematics, University of South Carolina}
\email{bradshap@mailbox.sc.edu}
\thanks{Peter Bradshaw received funding from NSF RTG grant DMS-1937241.}
\author[Abhishek Methuku]{Abhishek Methuku$^\dagger$}
\address{$^\dagger$Department of Mathematics, University of Illinois Urbana--Champaign}
\email{methuku@illinois.edu}
\thanks{Abhishek Methuku is supported by Simons Foundation Award SFI-MPS-TSM-00025583.}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}
In 2002, Vu conjectured that, for every fixed $\zeta>0$, every graph of maximum degree $\Delta$ in which any two distinct vertices have at most $\zeta\Delta$ common neighbors has list chromatic number at most $(\zeta+o(1))\Delta$. In this paper, we prove Vu's conjecture. We also provide further applications of our proof method.
\end{abstract}
\maketitle\enlargethispage{3pt}

\section{Introduction}

\subsection{Background on vertex-coloring and independent sets}

A classical result of Ajtai, Koml\'os, and Szemer\'edi~\cite{AjtaiKS,AjtaiKS81} shows that every $n$-vertex triangle-free graph with average degree at most $d$, where $d\ge2$, contains an independent set of size $\Omega((n/d)\log d)$. They used this result to establish the celebrated bound $R(3,k)=O(k^2/\log k)$ on Ramsey numbers. Shearer~\cite{Shearer} improved the bound on the size of the independent set to $(1-o(1))(n/d)\log d$ as $d\to\infty$.

Campos, Jenssen, Michelen, and Sahasrabudhe~\cite{CJMS} established an analogue of Shearer's theorem under a bound on the \emph{codegree} of two distinct vertices, that is, the number of their common neighbors. They showed that every $n$-vertex graph with maximum degree at most $\Delta$ and maximum codegree at most $2^{-7}\Delta/\log^7\Delta$ contains an independent set of size at least $(1-o(1))(n/\Delta)\log\Delta$. They used this result to show that there exists a sphere packing in $\mathbb R^d$ with density at least $(1-o(1))d\log d/2^{d+1}$ as $d\to\infty$, improving Rogers' 1947 bound by a factor of order $\log d$.

Many of these results on independent sets have counterparts for coloring. The \emph{list chromatic number} of a graph $G$, denoted by $\chi_\ell(G)$, is the least $k$ such that, whenever every vertex $v$ of $G$ is assigned a list $L(v)$ of $k$ colors, $G$ has a proper coloring in which every vertex $v$ receives a color from $L(v)$.

In 1995, Kim~\cite{Kim} proved that every graph with girth at least five and maximum degree at most $\Delta$ has list chromatic number at most $(1+o(1))\Delta/\log\Delta$. Independently, Johansson~\cite{Johansson} showed that every triangle-free graph with maximum degree at most $\Delta$ has list chromatic number at most $O(\Delta/\log\Delta)$. Molloy~\cite{Molloy} unified and strengthened these two results by improving the leading constant in Johansson's bound to match that in Kim's result.

Alon, Krivelevich, and Sudakov~\cite{AlonKS} used Johansson's theorem to prove a more general result that applies to \emph{locally sparse graphs}. They showed that if $G$ has maximum degree at most $\Delta$ and the neighborhood of every vertex spans at most $\Delta^2/f$ edges, where $2\le f\le\Delta^2$, then its chromatic number satisfies $\chi(G)=O(\Delta/\log f)$. Using a different method, Vu~\cite{Vu} generalized this result to list coloring.

\subsection{Vu's conjecture}

Given $\zeta>0$, how large can the chromatic number be in a graph $G$ with maximum degree at most $\Delta$ and maximum codegree at most $\zeta\Delta$? The neighborhood of every vertex of $G$ induces a graph of maximum degree at most $\zeta\Delta$ and hence spans at most $\zeta\Delta^2/2$ edges. For fixed $0<\zeta<1$, Vu's result above therefore gives $\chi_\ell(G)=O(\Delta/\log(2/\zeta))$. In 2002, Vu~\cite{Vu} conjectured the much stronger bound $\chi_\ell(G)\le(\zeta+o(1))\Delta$.

Vu~\cite[p.~109]{Vu} observed that this bound \textquotedblleft would be an amazing result,\textquotedblright\ in particular because it would imply a theorem of Kahn~\cite{Kahn} on the list chromatic index of linear hypergraphs. Here, a hypergraph is \emph{linear} if any two of its hyperedges have at most one vertex in common, and its \emph{list chromatic index} is the list chromatic number of its line graph. Kahn's theorem states that, for fixed $s$, every linear hypergraph of maximum degree at most $D$ whose hyperedges have size at most $s$ has list chromatic index at most $D+o(D)$. The line graph of such a hypergraph has maximum degree at most $sD$ and maximum codegree at most $D+s^2$, so Vu's conjecture indeed implies Kahn's theorem. Kahn's theorem, in turn, implies the asymptotic form of the Erd\H{o}s--Faber--Lov\'asz conjecture, which states that every linear hypergraph on $n$ vertices has chromatic index at most $n$. Kahn~\cite{KahnEFL} first proved this asymptotic form, with $n+o(n)$ colors, and Kang, Kelly, K\"uhn, Methuku, and Osthus proved the conjecture for all sufficiently large $n$~\cite{EFL}.

Kelly, K\"uhn, and Osthus~\cite{KKO} confirmed a special case of Vu's conjecture. They showed that $\chi_\ell(G)\le D+o(D)$ if $G$ is the union of graphs of maximum degree at most $D$, any two of which have at most one vertex in common, and each vertex belongs to at most $C$ of these graphs, where $C$ is fixed. Cook, Kang, Robinson, and Zwaneveld~\cite{CKRZ} showed that if $G$ is claw-free (that is, contains no induced $K_{1,3}$) and has maximum codegree at most $D$, then $\chi(G)\le D+3$. For general graphs, the first direct progress is due to Hurley, de Joannis de Verclos, and Kang. Their bound~\cite[Theorem~1.12]{HJK} implies the conjecture for ordinary coloring when $\zeta$ is close to $1$: for every $\eps>0$, it gives $\chi(G)\le(\zeta+\eps)\Delta$ whenever $\zeta>1-\eps^{2/3}/4$ and $\Delta$ is sufficiently large. As noted in~\cite{Vu,HJK}, Vu was primarily interested in the regime where $\zeta$ is close to $0$. In this regime, Bradshaw, Dhawan, Methuku, and Wigal~\cite{BDMW} showed that for every $\eps>0$ there exists $\zeta_0>0$ such that, for all sufficiently large $\Delta$ and all $\zeta\in[\log^{-32}\Delta,\zeta_0]$, every graph $G$ with maximum degree at most $\Delta$ and maximum codegree at most $\zeta\Delta$ satisfies
\[
                      \chi_\ell(G)\le(1+\eps)\zeta^{1/32}\Delta .
\]

In this paper, we prove Vu's conjecture in full.

\begin{theorem}\label{thm:vu}
For every $\eps>0$ there exists $\Delta_0$ such that the following holds for all $\Delta\ge\Delta_0$ and all $\zeta>0$. If $G$ is a graph with maximum degree at most $\Delta$ and maximum codegree at most $\zeta\Delta$, then
\[
                         \chi_\ell(G)\le(\zeta+\eps)\Delta .
\]
\end{theorem}

The coefficient of $\zeta$ in Theorem~\ref{thm:vu} is best possible. Indeed, if $\zeta\Delta$ is an integer with $1\le\zeta\Delta\le\Delta-1$, then the disjoint union of a complete graph on $\zeta\Delta+2$ vertices and a star with $\Delta$ leaves has maximum degree $\Delta$, maximum codegree $\zeta\Delta$, and list chromatic number $\zeta\Delta+2$.

\subsection{Two applications}

Our proof method gives two further results. In the first one, we only bound the codegree of adjacent vertices. Let $\Delta_e(G)$ be the maximum codegree of two adjacent vertices of $G$, which is at most the maximum codegree of $G$. We say that a graph is \emph{$K_{1,r}$-free} if it contains no induced $K_{1,r}$, so claw-free graphs are the case $r=3$. Cook, Kang, Robinson, and Zwaneveld~\cite[Theorem~1.4]{CKRZ} proved that $\chi(G)\le\Delta_e(G)+3$ for every claw-free graph $G$.

\begin{theorem}\label{thm:adjacent}
Let $r\ge3$ be a fixed integer. Every $K_{1,r}$-free graph $G$ of maximum degree $\Delta$ satisfies
\[
 \chi_\ell(G)\le(1+o(1))\Delta_e(G)
\]
as $\Delta\to\infty$.
\end{theorem}

This answers a question of Cook, Kang, Robinson, and Zwaneveld~\cite[Section~7]{CKRZ}, who asked whether there are hereditary graph classes (that is, classes closed under taking induced subgraphs) other than claw-free graphs in which the chromatic number is at most $(1+o(1))$ times the maximum codegree, apart from those where this follows from a bound in terms of the clique number. More generally, our proof shows that $\chi_\ell(G)\le\Delta_e(G)+o(\Delta)$ whenever $G$ is $K_{1,r}$-free with $r=o(\Delta)$.

Our second result extends the theorem of Kelly, K\"uhn, and Osthus~\cite[Theorem~1.1]{KKO} mentioned above. In their setting, $G_1,\ldots,G_m$ are graphs of maximum degree at most $D$, any two of these graphs have at most one vertex in common, and every vertex belongs to at most $C$ of them, where $C$ is fixed. They proved that the union of these graphs has list chromatic number at most $D+o(D)$. We show that the same bound holds even if any two of the graphs may have $o(D)$ vertices in common.

\begin{theorem}\label{thm:unions}
Fix a positive integer $C$. Let $G_1,\ldots,G_m$ be graphs of maximum degree at most $D$ such that every vertex belongs to at most $C$ of the graphs.
Suppose $|V(G_i)\cap V(G_j)|\le b$ for all $1\le i<j\le m$, where $b=o(D)$. Then, as $D\to\infty$,
\[
 \chi_\ell\left(\bigcup_{i=1}^m G_i\right)\le D+o(D).
\]
\end{theorem}

A similar relaxation of the Erd\H{o}s--Faber--Lov\'asz conjecture was suggested by Erd\H{o}s~\cite[Problem~9]{Erdos79}, who asked for the largest possible chromatic number of a union of $n$ complete graphs, each on at most $n$ vertices, if any two of them have at most $t$ vertices in common. Kang, Kelly, K\"uhn, Methuku, and Osthus~\cite{KKKMO} solved this problem.

\subsection{Notation}
All graphs are finite and simple. For a graph $G$, write $V(G)$ and $E(G)$ for the vertex set and the edge set of $G$, respectively. For $v\in V(G)$, write $N_G(v)$ for the neighborhood of $v$ and $\deg_G(v)=|N_G(v)|$ for the degree of $v$. Write $\Delta(G)$ for the maximum degree of $G$. A \emph{nonedge} of $G$ is a pair of distinct nonadjacent vertices.

A \emph{list assignment} $L$ gives every vertex $v$ a set $L(v)$ of colors. An \emph{$L$-coloring} assigns to every $v$ a color from $L(v)$. A coloring is \emph{proper} if adjacent vertices receive distinct colors. In a \emph{partial $L$-coloring} we color only a subset of the vertices. We always represent colors by integers, which naturally gives every set of colors a total order.

Let $F$ be a graph with edge weights $\beta_{xy}$ for $xy\in E(F)$.
For $X,Y\subseteq V(F)$ and $x\in V(F)$, write
\[
 e_F(X,Y)=\sum_{\substack{(x,y)\in X\times Y\\xy\in E(F)}}\beta_{xy},
 \qquad e_F(x,Y)=\sum_{y\in N_F(x)\cap Y}\beta_{xy}.
\]
We count ordered pairs, so an edge $xy$ inside $X\cap Y$ contributes
$2\beta_{xy}$ to $e_F(X,Y)$. In an unweighted graph, $\beta_{xy}=1$
for all $xy\in E(F)$. For a subgraph $F'$ of the underlying graph
of $F$, let $F-F'$ have vertex set $V(F)$, edge set $E(F)\setminus E(F')$
and the same weight $\beta_{xy}$ on every retained edge $xy$.

We write $\Prob$, $\E$ and $\Var$ for probability, expectation and variance, respectively, and $\mathbf 1_A$ for the indicator of an event $A$. All logarithms are natural. Unless stated otherwise, asymptotic notation refers to $\Delta\to\infty$.

\subsection{Structure of the paper}
Section~\ref{sec:overview} outlines the proof. Section~\ref{sec:prelim} gives the Lov\'asz Local Lemma and the concentration inequalities. Section~\ref{sec:reduction} reduces Theorem~\ref{thm:vu} to two propositions, one giving suitable weights on the nonedges of $G$ and the other giving the coloring. Section~\ref{sec:decomp} proves the first proposition using the regularity lemma. Section~\ref{sec:procedure} describes the coloring procedure and deduces the second proposition from Lemma~\ref{lem:round}, which concerns one round. Section~\ref{sec:roundproof} proves Lemma~\ref{lem:round}. Section~\ref{sec:applications} gives the proofs of Theorems~\ref{thm:adjacent} and~\ref{thm:unions}.

\section{Outline of the proof}\label{sec:overview}

Fix a sufficiently small $\eps>0$. Let $G$ have maximum degree at most
$\Delta$ and maximum codegree $\zeta\Delta$. Give every vertex $v$ a list $L(v)$
of $k=\lfloor(\zeta+\eps)\Delta\rfloor$ colors, and let
$\mathcal C=\bigcup_{v\in V(G)}L(v)$. We color $G$ in rounds using a
variant of the semirandom nibble method described in~\cite[Chapter 12]{MolloyReed}.

At the start of round $i$, every uncolored vertex $v$ has a probability
distribution $(w_i(v,c))_{c\in L(v)}$ on its color list.
We often refer to the values $w_i(v,c)$ as \emph{weights}.
Initially
$w_1(v,c)=\frac1k$ for each color $c\in L(v)$. We let $w_i(v,c)=0$ if $v$ is
colored, $c\notin L(v)$ or a neighbor of $v$ has received $c$.

We define a small quantity $\eta=\eps^5$, which is roughly equal to the probability that a given uncolored vertex $v \in V(G)$ is colored in a given round $i$.
In more detail, we choose a set of vertices of $G$ to be colored in each round as follows.
Independently for every $v\in V(G)$ and $c\in\mathcal C$,
we activate $c$ at $v$ with probability $\frac{\eta w_i(v,c)}{1+\eta w_i(v,c)}$.
Whenever $v$ activates $c$, we set the weight of $c$ to $0$ at every
neighbor of $v$, even if $v$ does not receive $c$; this ``wasteful'' step resembles the conflict resolution method of \cite[Chapter 12]{MolloyReed}.
If any activated
colors survive at a vertex $v$ (that is, were not also activated at a neighbor of $v$), we assign one of them to $v$. At every vertex $v$ left uncolored, we rescale
the weights so that $\sum_{c\in L(v)}w_{i+1}(v,c)=1$.

In our proof, we keep track of the \emph{weighted color degree} of each vertex-color pair $(v,c)$, defined as the quantity $w_i(N_G(v),c) = \sum_{z \in N_G(v)} w_i(z,c)$.
One novel ingredient of our method is that an activation of a color $c$ at a vertex $v$ can affect weights $w_i(z,c)$ both for neighbors $z \in N_G(v)$ and for nonneighbors $z \not \in N_G(v)$.
When $v$ activates $c$,
it is often likely that $v$ will be colored with $c$, so
we must reduce the weight of $c$ at all neighbors $z \in N_G(v)$ to zero in order to prevent these neighbors from being colored with $c$ in the future and creating a monochromatic edge in $G$.
However, if $v$ shares many neighbors with another vertex $u \in V(G)$,
then this decrease in the weight of $c$ at the neighbors of $v$
can cause the total weight of $c$ in $N_G(u)$ to change dramatically, leading to a large variance in $w_{i+1}(N_G(u),c)$.
When attempting to show that our nibble method produces a proper list coloring of $G$, such variance is undesirable, but such pairs $v,u$ are unavoidable when our graph $G$ has dense subgraphs.
Therefore, for each nonedge $vz$ of $G$, we
carefully choose a weight $q_{vz}$, and then when $v$ activates $c$, we increase the weight of $c$ at $z$ by a factor of $(1+q_{vz})$.
Our goal for using these weights is to ensure that on average, if an activation of $c$ at $v$ causes a large amount of weight of $c$ in $N_G(u)$ to be nullified,
then the weight of $c$ at many neighbors $z \in N_G(u)$ will increase and compensate for the initial loss. Our calculations show that the variance of the random variable $w_{i+1}(N_G(u),c)$ is large only when $u$ belongs to a dense subgraph of $G$, so we are able to use the regularity lemma to help us choose appropriate weights $q_{vz}$.

We give an example showing how appropriate weights $q_{vz}$ can be chosen in a simple scenario.
Suppose that $G$ is a $p$-random bipartite graph with parts $A$ and $B$ of size $n$, where $p \in (0,1)$ is a constant.
For simplicity,
consider a pair $u,v \in A$
with $pn$ neighbors each and with $p^2 n$ common neighbors, and suppose that $L(x)$ is the same for every vertex $x \in V(G)$.
Suppose also that each vertex-color pair $(x,c)$ with $c \in L(x)$ has weight $\frac 1k$.
Then, for each nonadjacent pair $(v,z) \in A \times B$,
we choose a weight $q_{vz}$ so that $1 + q_{vz} = \frac{1}{1-p}$.
Then,
whenever $v$ activates a color $c$,
$p^2 n$ neighbors of $u$ lose all of their weight in $c$ due to the activation of $c$ at $v$, and  $p(1-p)n$
neighbors of $u$
 increase their weight in $c$ by a factor of $\frac{1}{1-p}$.
Therefore, after the activation of $c$ at $v$, the weight of $c$ in $N_G(u)$ is
\[
p^2 n(0) + p(1-p) n \left (\frac 1k \right ) \left ( \frac 1{1-p} \right  ) = \frac{pn}{k},
\]
which is precisely the weight of $c$ in $N_G(u)$ before the activation.
Thus, by choosing appropriate weights $q_{vz}$, we can mitigate the dramatic variance in weighted color degrees introduced by dense subgraphs of $G$.
In order to ensure that weights do not become too large, we enforce a maximum on the weight of each vertex-color pair after each round.

When $G$ has a very dense subgraph such as a clique, the strategy above unfortunately is not sufficient for analyzing the weighted color degrees. Therefore, in our proof, rather than estimating a weighted color degree $w_{i+1}(N_G(v),c)$
directly, we introduce a quantity $Z_v(u,c)$ for each neighbor $u \in N_G(v)$,
chosen so that $Z_v(u,c)$ is an upper bound for the weight of $c$ at $u$ and so that relevant quantities involving $Z_v(u,c)$ also have small variance. The quantities $Z_v(u,c)$ are defined by computing what the weight of the pair $(u,c)$ would be if one ignored activations of certain vertices in $N_G(u)$.
This strategy of ignoring certain troublesome activations appears in work of Mahdian \cite{Mahdian} on strong edge coloring, as well as in Bradshaw, Dhawan, Methuku, and Wigal's \cite{BDMW} polynomial approximation of Vu's conjecture. In order to ensure that we do not ignore too many activations when computing quantities $Z_v(u,c)$,
we also keep track of weighted color degrees on specific subsets $T \subseteq N_G(v)$.
The task of balancing the small variance of quantities involving $Z_v(u,c)$
and the quality of $Z_v(u,c)$ as a good approximation for the weight of $c$ at $u$
is precisely where the maximum codegree of $G$ comes into play.

Using the analysis
of our nibble method described above, we show that with positive probability,
at the beginning of each round $i$ of our nibble,
the \emph{average color degree}
quantity satisfies
\[
 \overline d_i(v):=\sum_{c\in L(v)}w_i(v,c) w_i(N_G(v),c) \leq (1 - \eps^7)^{i-1} \frac{\Delta}{k} + 2 \eps \qquad (v\in V(G)).
\]
Thus, after sufficiently many rounds,
we reach a state in which each uncolored vertex in $G$ has average color degree less than $\frac 18$, at which point a standard application of the Lov\'asz Local Lemma allows us to extend our partial coloring to a proper $L$-coloring of $G$.

\vskip0pt plus 6\baselineskip\penalty-200\vskip0pt plus -6\baselineskip
\section{Preliminaries}\label{sec:prelim}

\subsection{Completing a partial coloring}

\begin{lemma}[Lov\'asz Local Lemma~{\cite{AlonSpencer}}]\label{lem:lll}
Let $\mathcal A$ be a finite family of events. For $A\in\mathcal A$, choose $\Gamma(A)\subseteq\mathcal A\setminus\{A\}$ so that $A$ is independent of the family $\mathcal A\setminus(\{A\}\cup\Gamma(A))$ taken jointly. Suppose there are numbers $x_A\in[0,1)$ satisfying
\[
           \Prob(A)\le x_A\prod_{B\in\Gamma(A)}(1-x_B)
                      \qquad(A\in\mathcal A).
\]
Then, with positive probability no event in $\mathcal A$ occurs.
In particular, for $q,d\ge0$ with $e q(d+1)\le1$, we have
$\Prob(\bigcup_{A\in\mathcal A}A)<1$ whenever
$\Prob(A)\le q$ and $|\Gamma(A)|\le d$ for every $A\in\mathcal A$.
\end{lemma}

\begin{lemma}[Finishing blow] \label{lem:finish}
Suppose every vertex $v$ of $G$ independently chooses a color $C_v$ from its list, and suppose
\[
                \sum_{u\in N_G(v)}\Prob(C_u=C_v)\le\frac18
                \qquad (v\in V(G)).
\]
Then, with positive probability the coloring is proper.
\end{lemma}
\begin{proof}
For $e=uv\in E(G)$, let $A_e=\{C_u=C_v\}$ and $x_e=2\Prob(A_e)\le\frac14$.
Since $A_e$ depends only on $C_u$ and $C_v$, we may take
$\Gamma(A_e)=\{A_f:f\in E(G)\setminus\{e\},\,f\cap e\ne\varnothing\}$
in Lemma~\ref{lem:lll}. By the hypothesis at $u$ and $v$,
\[
 \sum_{A_f\in\Gamma(A_e)}x_f
 \le 2\sum_{y\in N_G(u)}\Prob(C_y=C_u)
    +2\sum_{y\in N_G(v)}\Prob(C_y=C_v)\le\frac12.
\]
Consequently,
\[
 x_e\prod_{A_f\in\Gamma(A_e)}(1-x_f)
 \ge x_e\left(1-\sum_{A_f\in\Gamma(A_e)}x_f\right)
 \ge \frac12 x_e=\Prob(A_e).
\]
Lemma~\ref{lem:lll} gives a coloring with $C_u\ne C_v$ for every $uv\in E(G)$.
\end{proof}

\subsection{Concentration}\label{sec:concentration}

\begin{lemma}[Chernoff bounds]\label{lem:chernoff}
Let $a,b \in \mathbb R$ with $a < b$, and let $X_1,\ldots,X_n$ be independent random variables taking values in
$[a,b]$. Let $X=\sum_{j=1}^n(X_j-a)$ and $\mu=\E X$.
Then, for $0<\delta<1$ and $s>2e\mu$, we have
\[
 \Prob\bigl(X<(1-\delta)\mu\bigr)
 \le\exp\left(-\frac{\delta^2\mu}{2(b-a)}\right),
 \qquad
 \Prob(X>s)\le 2^{-\frac{s}{b-a}}.
\]
\end{lemma}
\begin{proof}
The random variables $\frac{X_j-a}{b-a}$, $1\le j\le n$, are independent
and take values in $[0,1]$. Apply the Chernoff bounds
of Dubhashi and Panconesi~\cite[Theorem~1.1]{DubhashiPanconesi} to
$\sum_{j=1}^n\frac{X_j-a}{b-a}=\frac{X}{b-a}$, with mean
$\frac{\mu}{b-a}$ and upper threshold $\frac{s}{b-a}$.
\end{proof}

In Section~\ref{sec:transition} we use the following form of Talagrand's inequality.
Let $\mathcal I$ index a finite family of independent trials, and write
$\omega=(\omega_j)_{j\in\mathcal I}$ for an outcome.
Let $X=X(\omega)$ be a bounded nonnegative random variable,
and let $d>0$.
Following Delcourt and Postle~\cite[Definition~4.3]{DP}, we say that $X$ is
\emph{$(1,d)$-observable} if for every outcome $\omega$,
there are values
$a_j=a_j(\omega)\in[0,d]$
for $j\in\mathcal I$ such that $\sum_{j\in\mathcal I}a_j\le X(\omega)$ and, for every outcome $\omega'$,
\[
 X(\omega')\ge X(\omega)-\sum_{\substack{j\in\mathcal I\\\omega'_j\ne\omega_j}}a_j .
\]
We call $a_j$ the \emph{certificate weight} of trial $j$ at $\omega$.

\begin{lemma}[Talagrand's inequality]\label{lem:talagrand}
Let $X$ be a $(1,d)$-observable random variable and let $\tau>0$. Suppose $\E X=O(\tau)$ and $d=o(\tau)$ as $\Delta\to\infty$. Then,
\[
 \Prob\bigl(|X-\E X|>\tau\bigr)\le\exp\left(-\Omega\left(\frac{\tau}{d}\right)\right).
\]
\end{lemma}
\begin{proof}
Since $96\sqrt{d\,\E X}+128d=o(\tau)$, Theorem~4.4 of Delcourt and Postle~\cite{DP} with $r=1$ and no exceptional outcomes gives
\[
 \Prob\bigl(|X-\E X|>\tau\bigr)\le 4\exp\left(-\frac{\tau^2}{8d(4\E X+\tau)}\right)\le\exp\left(-\Omega\left(\frac{\tau}{d}\right)\right).\qedhere
\]
\end{proof}

\section{Reduction of Theorem \ref{thm:vu} to two propositions}\label{sec:reduction}
Proposition~\ref{prop:decomposition} constructs the weights $q_{uz}$ from Section~\ref{sec:overview} under a weaker hypothesis on common neighborhoods than that of Theorem~\ref{thm:vu}. Proposition~\ref{prop:coloring} gives a proper list coloring using only properties~\ref{d:coefficients} and~\ref{d:omit} below.

Throughout the rest of the paper, we use the hierarchy
\[
                    1\gg\eps\gg\kappa\gg\rho\gg \frac{1}{\Delta} .
\]
We choose the parameters from left to right, taking every term after
$1$ sufficiently small in terms of the preceding terms.
The notation $\exp(-\Omega(\Delta))$ in Section~\ref{sec:roundproof} denotes an
upper bound of $\exp(-b\Delta)$ for some $b>0$ independent of
$\Delta$, $|V(G)|$, the lists and the current partial coloring.

Let $G$ have maximum degree at most $\Delta$ and let $0\le\zeta\le1$.
Let $k=\lfloor(\zeta+\eps)\Delta\rfloor$.
We may assume throughout that $\Delta$ is an integer. For Theorem~\ref{thm:vu}, we may take $\zeta\Delta$ to be the maximum codegree of $G$.

For every $v\in V(G)$ we choose a spanning subgraph $H_v$ of $G$.
When we estimate the weight of a color $c$ on a set $T\subseteq N_G(v)$,
we ignore the effect at $u\in T$ of activations of $c$ at $z\in N_{H_v}(u)$.

For $u,z\in V(G)$, let $q_{uz}=q_{zu}\ge0$, where $q_{uz}=0$ for
$u=z$ or $uz\in E(G)$. We use the same weights $q_{uz}$ for every
$v\in V(G)$. Let $J$ be the weighted graph on $V(G)$ with
$E(J)=E(G)\cup\{uz:u,z\in V(G),\,q_{uz}>0\}$. The weight of $uz$ in $J$ is
\[
 \beta_{uz}=-1\quad\text{if }uz\in E(G),\qquad
 \beta_{uz}=q_{uz}\quad\text{if }uz\in E(J)\setminus E(G).
\]
For any spanning subgraph $H_v$ of $G$, any $u\in V(G)$ and any
$Z\subseteq V(G)$, we have
\[
 e_{J-H_v}(u,Z)=\sum_{z\in Z}q_{uz}-|(N_G(u)\setminus N_{H_v}(u))\cap Z|.
\]
We require the following properties of the weights $q_{uz}$ and graphs $H_v$.

\begin{enumerate}[label=\textup{(D\arabic*)},ref=\textup{(D\arabic*)}]
\item\label{d:coefficients} For $u,z\in V(G)$, we have $0\le q_{uz}=q_{zu}\le\eps^{-3}$, with $q_{uz}=0$ if $u=z$ or $uz\in E(G)$. For every $u\in V(G)$,
\[
 \sum_{z\in V(G)}q_{uz}\le2\Delta,\qquad
 |\{z\in V(G):q_{uz}>0\}|\le\Delta^2.
\]

\item\label{d:omit} For every $v\in V(G)$, there exists a spanning subgraph $H_v\subseteq G$ of maximum degree at most $(\zeta+\eps^2)\Delta$ satisfying
\[
                \sum_{u\in N_G(v)}\bigl|e_{J-H_v}(u,Z)\bigr|\le\kappa\Delta^2
                \qquad (Z\subseteq V(G),\ |Z|\le\Delta).
\]
\end{enumerate}

We use~\ref{d:omit} in the following weighted form in the proof of Lemma~\ref{lem:sum-variance}.

\begin{corollary}\label{cor:weighted-d2}
Let $K>0$, let $v\in V(G)$ and let $H_v$ satisfy~\ref{d:omit}. Suppose the real numbers $a_z$ for $z\in V(G)$ satisfy
\[
 |a_z|\le\frac{K}{\Delta}\quad(z\in V(G)),\qquad \sum_{z\in V(G)}|a_z|\le K.
\]
Then,
\[
 \sum_{y\in N_G(v)}\left|\sum_{z\in N_{J-H_v}(y)}a_z\beta_{yz}\right|\le2K\kappa\Delta.
\]
\end{corollary}
\begin{proof}
By homogeneity, we may assume $K=1$. First suppose $a_z\ge0$ for all $z\in V(G)$. The vector $(\Delta a_z)_{z\in V(G)}$ belongs to the polytope $\mathcal X$ defined by
\[
 0\le x_z\le1\quad(z\in V(G)),\qquad \sum_{z\in V(G)}x_z\le\Delta.
\]
We observe that all vertices of $\mathcal X$ are integral.
Indeed, if $\mathbf x \in \mathcal X$ has only one non-integer coordinate $x_w$, then $\sum_{z \in V(G)} x_z < \Delta$, so there exists a sufficiently small value $t > 0$ such that 
$\mathbf x + t \mathbf e_w,\  \mathbf x - t \mathbf e_w \in \mathcal X$, so that
$\mathbf x $ is the average of two distinct points in $\mathcal X$ and hence is not a vertex.
(Here, $\mathbf e_w$ is the unit vector with a single $1$ in its $w$ entry.)
Furthermore, if $\mathbf x \in \mathcal X$ has at least two non-integer coordinates $x_u$ and $x_w$, then there exists a sufficiently small value $t > 0$ such that $\mathbf x + t (\mathbf e_u - \mathbf e_w), \ \mathbf x + t (\mathbf e_w - \mathbf e_u) \in \mathcal X$, so that $\mathbf x$ is the average of two distinct points in $\mathcal X$ and hence is not a vertex.
Thus, every vertex of $\mathcal X$ is integral.

Hence, $(\Delta a_z)_{z\in V(G)}$ is a convex combination of the indicator vectors of sets $Z\subseteq V(G)$ with $|Z|\le\Delta$. By convexity of the absolute value function and~\ref{d:omit},
\[
 \sum_{y\in N_G(v)}\left|\sum_{z\in N_{J-H_v}(y)}a_z\beta_{yz}\right|\le\frac{1}{\Delta}\cdot\kappa\Delta^2=\kappa\Delta.
\]
For arbitrary real weights, let $a_z^+=\max\{a_z,0\}$ and $a_z^-=\max\{-a_z,0\}$ for $z\in V(G)$.
Then, $a_z=a_z^+-a_z^-$ and $0\le a_z^+,a_z^-\le |a_z|$. By the triangle inequality and the bound for nonnegative weights,
\begin{align*}
 \sum_{y\in N_G(v)}\left|\sum_{z\in N_{J-H_v}(y)}a_z\beta_{yz}\right|
 &=\sum_{y\in N_G(v)}\left|\sum_{z\in N_{J-H_v}(y)}a_z^+\beta_{yz}-\sum_{z\in N_{J-H_v}(y)}a_z^-\beta_{yz}\right|\\
 &\le\sum_{y\in N_G(v)}\left|\sum_{z\in N_{J-H_v}(y)}a_z^+\beta_{yz}\right|+\sum_{y\in N_G(v)}\left|\sum_{z\in N_{J-H_v}(y)}a_z^-\beta_{yz}\right|\\
 &\le\kappa\Delta+\kappa\Delta=2\kappa\Delta.\qedhere
\end{align*}
\end{proof}

For Theorem~\ref{thm:vu}, we have a bound on the codegree of every pair of vertices. For Theorems~\ref{thm:adjacent} and~\ref{thm:unions}, we will only find one pair of codegree at most $\zeta\Delta$ in every set of at least $\delta\Delta$ vertices, for a suitable $\delta>0$. The following proposition with $s=2$ covers both cases, and its proof is the same for general $s$.

\begin{proposition}\label{prop:decomposition}
Fix an integer $s\ge2$ and let $\eps$ be sufficiently small in terms of $s$. Then, there exists $\delta=\delta(\kappa,\rho)>0$ such that the following holds for all sufficiently large $\Delta$.
Suppose every set of at least $\delta\Delta$ vertices of $G$ contains $s$ distinct vertices with at most $\zeta\Delta$ common neighbors.
Then, $G$ admits weights $q_{uz}$ satisfying~\ref{d:coefficients} and~\ref{d:omit}.
\end{proposition}

\begin{proposition}\label{prop:coloring}
Suppose $G$ admits weights $q_{uz}$ satisfying~\ref{d:coefficients} and~\ref{d:omit}. Then, $G$ has a proper $L$-coloring for every list assignment $L$ with $|L(v)|=k$ for all $v\in V(G)$.
\end{proposition}

To obtain Theorem~\ref{thm:vu}, take $s=2$ in Proposition~\ref{prop:decomposition} and apply Proposition~\ref{prop:coloring}.

\section{Proof of Proposition~\ref{prop:decomposition}}\label{sec:decomp}

In this section, we prove Proposition \ref{prop:decomposition}
by finding weights $q_{uz}$ for $G$ that satisfy \ref{d:coefficients} and~\ref{d:omit}.
For a graph $F$ and disjoint nonempty sets $A,B\subseteq V(F)$, write
$d_F(A,B)=\frac{e_F(A,B)}{|A||B|}$. An \emph{equipartition} of a set is a partition
in which any two parts differ in size by at most one.
We use the following form of the regularity lemma.

\begin{regularitylemma}[see Alon and Stav~{\cite[Lemma~3.5]{AlonStav}}]
Let $0<\alpha<1$,
and let $m$ be a positive integer. Then, there exists
an integer $N=N(\alpha,m)$ with the following property.
Suppose
that $F$ is a graph on at least $N$ vertices and every edge of $F$ is assigned a color in $\{1,2\}$.
For $\ell\in\{1,2\}$, let $F_\ell$ be the spanning subgraph formed by the edges of color $\ell$.
Then, $V(F)$ admits an equipartition into $n$ parts $V_1,\ldots,V_n$,
where $m\le n\le N$, such that for all but at most $\alpha\binom{n}{2}$ pairs
$1\le i<j\le n$, we have
\[
 |d_{F_\ell}(X,Y)-d_{F_\ell}(V_i,V_j)|<\alpha
\]
for $\ell\in\{1,2\}$ and all $X\subseteq V_i$ and $Y\subseteq V_j$
with $|X|,|Y|\ge\alpha|V_i|$.
\end{regularitylemma}

\subsection{Finding a regular pair}

\begin{lemma}\label{lem:local-pair}
Let $F_1$ and $F_2$ be edge-disjoint graphs on a common vertex set $S$,
where $|S|\le2\Delta$ and $|E(F_1)|\ge\kappa^2\Delta^2$. Then, there are
disjoint sets $A,B\subseteq S$ of size at least $\sigma\Delta$,
where $\sigma>0$ depends only on $\kappa$ and $\rho$, such that
$d_{F_1}(A,B)\ge\kappa^3$ and the following hold for $F\in\{F_1,F_2\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all subsets $X\subseteq A$ and $Y\subseteq B$ with $|X|\ge\rho|A|$ and
$|Y|\ge\rho|B|$, we have $|d_F(X,Y)-d_F(A,B)|\le\rho$.
\item For every $x\in A$, we have
$\left|\frac{|N_F(x)\cap B|}{|B|}-d_F(A,B)\right|\le\rho$, and similarly with $A$ and $B$ interchanged.
\end{enumerate}
\end{lemma}
\begin{proof}
Color the edges of $F_1$ red and the edges of $F_2$ blue. Since $|S|\ge\kappa\Delta$, we may apply the two-color regularity lemma
to $F_1\cup F_2$ with $\alpha=\frac12\rho^2$ and $m=\lceil\rho^{-2}\rceil$ to obtain an equipartition $V_1,\ldots,V_n$ of $S$.
We call a pair of parts \emph{regular} in a color if (i) holds for the corresponding graph with $\rho^2$ in place of $\rho$.
Since $|V_i|\le2|V_j|$ for any two parts, all but at most $\frac12\rho^2\binom{n}{2}$ pairs are regular in both colors.
At most $O(\rho^2)|S|^2$ red edges lie within parts or in pairs irregular
in either color. Pairs of red density below $2\kappa^3$ contain at most
$\kappa^3|S|^2$ red edges. Hence, some pair is regular in both colors
and has red density at least $2\kappa^3$.

From both sides delete the vertices violating (ii) in either color with
tolerance $\rho^2$. By regularity, we delete at most a $4\rho^2$-fraction
of either side. The density in either color changes by at most $\rho^2$,
and the proportion of neighbors of any remaining vertex on the opposite
side changes by at most $4\rho^2$. Thus, the remaining pair satisfies
(i) and (ii). Both sides have size at least $\sigma\Delta$ for some
$\sigma>0$ since $|S|\ge\kappa\Delta$ and the equipartition has a bounded
number of parts.
\end{proof}

\subsection{Choosing the weights}

Let $M=\frac12\eps^{-3}$. Initially all edges of $G$ are red and all
weights $q_{xy}$ are $0$. A nonedge $xy$ is blue precisely when $q_{xy}<M$.
While some set $S$ of at most $2\Delta$ vertices spans at least
$\kappa^2\Delta^2$ red edges, apply Lemma~\ref{lem:local-pair} to the
red graph $F_1$ and blue graph $F_2$ on $S$. For the resulting pair $(A,B)$,
write $p=d_{F_1}(A,B)$ and $b=d_{F_2}(A,B)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $b\ge\frac pM$, increase $q_{xy}=q_{yx}$ by $\frac pb$ for every
blue pair $xy$ between $A$ and $B$.
\item If $b<\frac pM$, mark $(A,B)$.
\end{enumerate}
In case (i), the total weight added to the blue pairs between $A$ and $B$ equals the number of red edges between $A$ and $B$, so the two cancel out. In case (ii), there are too few blue pairs for this, and we will instead use the red edges between $A$ and $B$ to construct the graphs $H_v$.
In both cases, remove the red color from all red edges between $A$ and $B$.
Repeat until no such $S$ exists. Every step removes at least one red edge.
Let $\mathcal P$ be the family of selected pairs and let $D$ be the spanning
subgraph of $G$ consisting of the edges that lost their red color in (ii).
For $\pi=(A,B)\in\mathcal P$, write $\pi(x)=B$ if $x\in A$, $\pi(x)=A$ if
$x\in B$, and $\pi(x)=\varnothing$ otherwise.

\begin{lemma}\label{lem:pair-weights}
The weights satisfy~\ref{d:coefficients}. For every $x\in V(G)$, we have
\begin{equation}\label{eq:budget}
 \sum_{\pi\in\mathcal P}|\pi(x)|\le2\kappa^{-3}\Delta,\qquad
 \left|\bigcup_{\substack{\pi\in\mathcal P\\\pi\text{ marked}}}\bigl(\pi(x)\setminus N_G(x)\bigr)\right|\le\frac{4\Delta}{M}.
\end{equation}
\end{lemma}
\begin{proof}
When we select $\pi=(A,B)$ with $x\in A$, we remove the red color from at
least $(p-\rho)|B|\ge\frac12\kappa^3|B|$ edges at $x$. The same bound
holds with $A,B$ interchanged. Since every edge loses its red color at most
once, $\sum_{\pi\in\mathcal P}|\pi(x)|\le2\kappa^{-3}\Delta$.

In case (i), the increase in $\sum_{y\in V(G)}q_{xy}$ is at most
$\frac pb(b+\rho)|B|\le 2(p-\rho)|B|$ for $x\in A$.
Hence, $\sum_{y\in V(G)}q_{xy}\le2\Delta$. Every increase lies between
$\kappa^3$ and $M$, and only weights below $M$ can increase. Thus,
$q_{xy}\le2M=\eps^{-3}$ and
$|\{y\in V(G):q_{xy}>0\}|\le2\kappa^{-3}\Delta\le\Delta^2$.

In case (ii), at most $(b+\rho)|B|\le\frac2M(p-\rho)|B|$ pairs from $x\in A$
to $B$ are blue. Thus, at most $\frac{2\Delta}M$ nonneighbors $y$ of $x$
satisfy $y\in \pi(x)$ for some $\pi$ marked while $xy$ was blue.
For every other nonneighbor $y$ of $x$ with $y\in \pi(x)$ for some marked $\pi$,
we have $q_{xy}\ge M$. Since $\sum_{y\in V(G)}q_{xy}\le2\Delta$, at most
$\frac{2\Delta}M$ such vertices $y$ exist.
\end{proof}

\begin{lemma}\label{lem:cuts}
Let $T,Z\subseteq V(G)$ with $|T|,|Z|\le\Delta$. Then,
$\sum_{x\in T}|e_{J-D}(x,Z)|\le6\kappa^2\Delta^2$.
\end{lemma}
\begin{proof}
A nonedge can receive several weight increases. We count every increase
separately, together with the red edges removed in the same step. Fix a step of
type (i) and use $A,B,F_1,F_2,p,b$ from the start of the step.
For $X\subseteq A$ and $Y\subseteq B$,
\[
 \left|\frac pb e_{F_2}(X,Y)-e_{F_1}(X,Y)\right|
 \le (1+M)\rho\bigl(|X||B|+|A||Y|\bigr).
\]
Indeed, Lemma~\ref{lem:local-pair}(i) gives the bound
$(1+M)\rho|X||Y|$ if $|X|\ge\rho|A|$ and $|Y|\ge\rho|B|$.
Otherwise use $(1+M)|X||Y|$.

At termination $T\cup Z$ spans fewer than $\kappa^2\Delta^2$ red edges.
Summing the preceding estimate for $(X,Y)=(T\cap A,Z\cap B)$ and
$(Z\cap A,T\cap B)$ over the pairs selected in (i), we obtain
\[
 |e_{J-D}(T,Z)|\le 2\kappa^2\Delta^2+
 (1+M)\rho\sum_{\pi\in\mathcal P}\left(\sum_{x\in T}|\pi(x)|+\sum_{z\in Z}|\pi(z)|\right)
 \le3\kappa^2\Delta^2
\]
by~\eqref{eq:budget}. Apply the bound separately to the
vertices $x\in T$ with $e_{J-D}(x,Z)\ge0$ and those with $e_{J-D}(x,Z)<0$.
\end{proof}

\subsection{Bounding the maximum degree}

\begin{proof}[Proof of Proposition~\ref{prop:decomposition}]
Lemma~\ref{lem:pair-weights} gives~\ref{d:coefficients}. Fix $v\in V(G)$
and let $T=N_G(v)$. Since $|\pi(x)|\ge\sigma\Delta$ whenever $x$ belongs
to $\pi$, every vertex belongs to at most $r=\frac{2}{\sigma\kappa^3}$
pairs. Let $\mathcal Q$ consist of the marked pairs $(A,B)$ with
$|(A\cup B)\cap T|\ge\frac{\kappa^2\Delta}{r}$. Counting incidences
with $T$ gives $|\mathcal Q|\le\frac{r^2}{\kappa^2}$.

Keep only the edges of $D$ that lost their red color when we selected a pair in $\mathcal Q$. For every
$z\in V(G)$, we lose at most $r\cdot\frac{\kappa^2\Delta}{r}=\kappa^2\Delta$
neighbors of $z$ in $T$. For every $x\in V(G)$, the remaining neighbors of $x$ belong to
$N_{\mathcal Q}(x)=\bigcup_{\pi\in\mathcal Q}\pi(x)$.

Since $\pi(x)$ has at most three possible values for fixed $\pi$, at most $3^{|\mathcal Q|}$ distinct sets $N_{\mathcal Q}(x)$ occur.
Choose $\delta>0$ so that $3^{\frac{r^2}{\kappa^2}}\delta\le\kappa^2$.
Suppose $W\subseteq V(G)$ satisfies $N_{\mathcal Q}(x)=W$ for at least $\delta\Delta$ vertices $x$.
By hypothesis, we may choose $s$ of these vertices $x_1,\ldots,x_s$ with at most $\zeta\Delta$ common neighbors.
By~\eqref{eq:budget},
\[
 |W|\le\left|\bigcap_{j=1}^s N_G(x_j)\right|+\sum_{j=1}^s|W\setminus N_G(x_j)|
 \le\left(\zeta+\frac{4s}{M}\right)\Delta\le(\zeta+\eps^2)\Delta.
\]
Hence, at most $3^{|\mathcal Q|}\delta\Delta\le\kappa^2\Delta$ vertices $x$ satisfy
$|N_{\mathcal Q}(x)|>(\zeta+\eps^2)\Delta$. Isolate all such vertices to obtain $H_v$.
Then, $\Delta(H_v)\le (\zeta+\eps^2)\Delta$ and, for every $Z\subseteq V(G)$
with $|Z|\le\Delta$, Lemma~\ref{lem:cuts} gives
\[
 \sum_{x\in T}|e_{J-H_v}(x,Z)|\le 6\kappa^2\Delta^2+\kappa^2\Delta^2+
 2\kappa^2\Delta^2\le\kappa\Delta^2.\qedhere
\]
\end{proof}

\section{The coloring procedure}\label{sec:procedure}

To prove Proposition~\ref{prop:coloring},
we consider a nonempty graph $G$ with maximum degree at most $\Delta$.
Our goal is to construct a proper partial
$L$-coloring
of $G$
that extends to a proper $L$-coloring by Lemma~\ref{lem:finish}.
We assume~\ref{d:coefficients}
and~\ref{d:omit} hold for $G$. For every $v\in V(G)$,
fix a graph $H_v$ as in~\ref{d:omit} and a list $L(v)$ of $k$ colors. Let $\mathcal C=\bigcup_{v\in V(G)}L(v)$.

\subsection{The induction hypothesis}\label{sec:invariant}
Below, we define an iterative algorithm that produces a partial coloring of our graph $G$.
We run $I-1$ rounds
of this algorithm, where $I=1+\lceil\eps^{-9}\rceil$.
For $1\le i\le I$, $v\in V(G)$ and $c\in\mathcal C$, write $w_i(v,c)$
for the weight of $c$ at $v$ after $i-1$ rounds. For $T\subseteq V(G)$, let
\[
 w_i(T,c)=\sum_{u\in T}w_i(u,c),\qquad
 \overline d_i(v)=\sum_{\gamma\in L(v)}w_i(v,\gamma)w_i(N_G(v),\gamma).
\]
For $v\in V(G)$, let
\[
 \cT_v=\{N_G(v)\}\cup\{N_{H_x}(v):x\in N_G(v)\}.
\]
For $T\subseteq V(G)$ with $|T|\le\Delta$, let
\[
 d_i(T)=\max\left\{\eps,(1-\eps^7)^{i-1}\frac{|T|}{k}\right\},
 \qquad \cE_i(T)=\{c\in\mathcal C:w_i(T,c)>d_i(T)\}.
\]
We call the colors in $\cE_i(T)$ \emph{exceptional on $T$}.
In particular, we count the exceptional colors on $N_G(v)$
among all colors in $\mathcal C$, including those outside $L(v)$.

We use $\frac{K_i}{\Delta}$ as an upper bound on $w_i(v,c)$ and $\alpha_i\Delta$ as an upper bound on $|\cE_i(T)|$ for $T\in\cT_v$.
Let $K_1=\eps^{-2}$ and $\alpha_1=\sqrt{\kappa}$. For $1\le i<I$, let
\[
 K_{i+1}=\exp(K_i),\qquad \alpha_{i+1}=\sqrt{\alpha_i}.
\]
As $I$ and $K_I$ depend only on $\eps$, we choose $\kappa$ small enough that $\alpha_I K_I^2\le\eps$ and $2K_I^4\sqrt{\kappa}<1$.

\noindent\textbf{Property $P(i)$.}
After $i-1$ rounds, we have a proper partial $L$-coloring with nonnegative
weights. We have $w_i(v,c)=0$ if $v$ is colored, $c\notin L(v)$ or some
neighbor of $v$ has color $c$. We also require the following bounds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{List weights.} For every uncolored vertex $v$,
$\sum_{c\in L(v)}w_i(v,c)=1$. For every $v\in V(G)$ and $c\in\mathcal C$,
$w_i(v,c)\le \frac{K_i}{\Delta}$.
\item \emph{Exceptional colors.} For every $v\in V(G)$ and $T\in\cT_v$,
$|\cE_i(T)|\le\alpha_i\Delta$.
\end{enumerate}

\begin{lemma}\label{lem:consequences}
Let $1\le i\le I$ and suppose $P(i)$ holds. Then, for every $v\in V(G)$, we have
\[
 \overline d_i(v)\le d_i(N_G(v))+\alpha_i K_i^2\le\frac{2}{\eps}.
\]
Moreover, $\overline d_I(v)\le2\eps$ when $i=I$, and
$d_i(N_{H_v}(u))\le1-3\eps^2$ for every $u\in N_G(v)$.
\end{lemma}
\begin{proof}
Fix $v\in V(G)$ and write $N=N_G(v)$. By definition,
\[
 \overline d_i(v)
 =\sum_{c\in L(v)\setminus\cE_i(N)}w_i(v,c)w_i(N,c)
  +\sum_{c\in L(v)\cap\cE_i(N)}w_i(v,c)w_i(N,c).
\]
For $c\in L(v)\setminus\cE_i(N)$, we have $w_i(N,c)\le d_i(N)$.
For $c\in L(v)\cap\cE_i(N)$, $P(i)$(i) gives
$w_i(v,c)\le\frac{K_i}{\Delta}$ and $w_i(N,c)\le\frac{|N|K_i}{\Delta}\le K_i$.
Since $\sum_{c\in L(v)}w_i(v,c)\le1$ and $|\cE_i(N)|\le\alpha_i\Delta$, we obtain
\begin{align*}
 \overline d_i(v)
 &\le d_i(N)\sum_{c\in L(v)\setminus\cE_i(N)}w_i(v,c)
      +\sum_{c\in L(v)\cap\cE_i(N)}\frac{K_i^2}{\Delta}
      \le d_i(N)+\alpha_i K_i^2.
\end{align*}
For sufficiently large $\Delta$, we have
$\frac34\eps\Delta\le k\le2\Delta$. Hence,
$d_i(N)+\alpha_i K_i^2\le \frac{4}{3\eps}+\eps\le\frac{2}{\eps}$.
Since $(1-\eps^7)^{I-1}\frac{\Delta}{k}\le \frac{4}{3\eps}e^{-\eps^{-2}}\le\eps$,
we have $d_I(N)=\eps$. For $i=I$, we obtain
$\overline d_I(v)\le d_I(N)+\alpha_IK_I^2\le2\eps$.

Finally, $k-(\zeta+\eps^2)\Delta\ge(\eps-\eps^2)\Delta-1
\ge\frac12\eps\Delta\ge3\eps^2k$. For every $u\in N_G(v)$, property~\ref{d:omit} gives
\[
 d_i(N_{H_v}(u))\le\max\left\{\eps,\frac{(\zeta+\eps^2)\Delta}{k}\right\}
 \le1-3\eps^2.\qedhere
\]
\end{proof}

\subsection{One round of the nibble procedure}
\label{sec:nibble}
Below, we define how round $i$ of our nibble procedure is executed, for each $i \in [1,I-1]$.
Suppose $P(i)$ holds at the start of round $i$.
Let $\eta=\eps^5$. For each $z\in V(G)$ and $c\in\mathcal C$, let $\lambda_{zc}=\eta w_i(z,c)$.

\begin{enumerate}[label=\textup{(W\arabic*)},ref=\textup{(W\arabic*)}]
\item\label{w:activate} \emph{Activations.}
Independently for each
$z\in V(G)$ and $c\in\mathcal C$, let $z$ activate $c$
 with probability $\frac{\lambda_{zc}}{1+\lambda_{zc}}$.
For $z\in V(G)$ and $c\in\mathcal C$, define $\xi_{zc}=1$ if $z$ activates $c$, and define
$\xi_{zc}=-\lambda_{zc}$ otherwise.

\item\label{w:prod} \emph{Provisional weights.}
For every $v\in V(G)$ and $c\in\mathcal C$, set
\[
 w'(v,c)=w_i(v,c)\prod_{z\in N_J(v)}(1+\beta_{vz}\xi_{zc}).
\]
\item \label{w:trunc} \emph{Truncated weights.} For each $v \in V(G)$ and $c \in \mathcal C$, set
\[
 w^*(v,c)=\min\left\{w'(v,c),\frac{K_{i+1}}{2\Delta}\right\},\qquad
 \ell_i^*(v)=\sum_{c\in L(v)}w^*(v,c).
\]
\item\label{w:offers} \emph{Offers.} For every $c\in\mathcal C$ and every $z\in V(G)$ activating $c$,
\emph{offer} $c$ to $z$ if and only if no neighbor of $z$ activates $c$.

\item\label{w:norm} \emph{Coloring.}
If $\ell_i^*(v)<1-\eps^8$ for some vertex $v$ uncolored at the
start of round $i$, declare the round unsuccessful and stop.
Otherwise, give every vertex receiving an offer the first of its
offered colors.
\item \label{w:normalization} \emph{Normalization.}
For every $c\in\mathcal C$, set $w_{i+1}(v,c)=0$
for every colored vertex $v$. For every vertex $v$ still
uncolored and each $c  \in \mathcal C$, set $
 w_{i+1}(v,c)=\frac{w^*(v,c)}{\ell_i^*(v)}.$
\end{enumerate}

As $\beta_{vz} = -1$ for each edge $vz \in E(G)$ and $\xi_{zc} = 1$ whenever $z$ activates $c$,
we see that $w'(v,c) = w^*(v,c) = w_{i+1}(v,c) = 0$ whenever a neighbor of $v$ activates $c$, and thus $c$ is never subsequently offered to $v$.
Furthermore, it is straightforward to show (see Lemma \ref{lem:expected-provisional}) that $w'(v,c) \geq 0$ for all pairs $(v,c)$, and hence that all weights are always nonnegative. Therefore, to prove that Property $P(i+1)$ holds after a successful execution of round $i$, it suffices to establish the conditions (i) and (ii).

\begin{lemma}\label{lem:xi-moments}
Suppose that
a partial coloring of $G$ 
is fixed, along with a weight assignment on color lists, and that one round of the nibble procedure is executed.
Then, for each $z\in V(G)$ and $c\in\mathcal C$,
\[
 \E\xi_{zc}=0\qquad\text{and}\qquad \E[\xi_{zc}^2]=\lambda_{zc}.
\]
Moreover, for $c\in\mathcal C$, $u,y\in V(G)$, $S\subseteq N_J(u)$ and $R\subseteq N_J(y)$, we have
\[
 \E\left[\prod_{z\in S}(1+\beta_{uz}\xi_{zc})\right]=1
\]
and
\[
 \E\left[\prod_{z\in S}(1+\beta_{uz}\xi_{zc})\prod_{z\in R}(1+\beta_{yz}\xi_{zc})\right]
 =\prod_{z\in S\cap R}(1+\lambda_{zc}\beta_{uz}\beta_{yz}).
\]
\end{lemma}
\begin{proof}
Fix $c\in\mathcal C$. For every $z\in V(G)$, $\xi_{zc}$ takes the values $1$ and $-\lambda_{zc}$
with probabilities $\frac{\lambda_{zc}}{1+\lambda_{zc}}$ and
$\frac{1}{1+\lambda_{zc}}$, respectively. Thus,
\begin{align*}
 \E\xi_{zc}
 &=1\cdot\frac{\lambda_{zc}}{1+\lambda_{zc}}
    -\lambda_{zc}\cdot\frac{1}{1+\lambda_{zc}}=0,\\
 \E[\xi_{zc}^2]
 &=1^2\cdot\frac{\lambda_{zc}}{1+\lambda_{zc}}
    +\lambda_{zc}^2\cdot\frac{1}{1+\lambda_{zc}}=\lambda_{zc}.
\end{align*}
For $z\in S$, we have $\E[1+\beta_{uz}\xi_{zc}]=1$, and for $z\in R$, we have $\E[1+\beta_{yz}\xi_{zc}]=1$.
For $z\in S\cap R$, we obtain
\begin{align*}
 \E[(1+\beta_{uz}\xi_{zc})(1+\beta_{yz}\xi_{zc})]
 &=1+(\beta_{uz}+\beta_{yz})\E\xi_{zc}+\beta_{uz}\beta_{yz}\E[\xi_{zc}^2]\\
 &=1+\lambda_{zc}\beta_{uz}\beta_{yz}.
\end{align*}
Both product identities follow by independence of $\xi_{zc}$ for $z\in S\cup R$.
\end{proof}

We prove the following lemma in Section~\ref{sec:roundproof}.

\begin{lemma}\label{lem:round}
Suppose $1\le i<I$ and $P(i)$ holds at the start of round $i$. Then, with positive probability, round $i$ succeeds and yields a partial coloring and weights satisfying $P(i+1)$.
\end{lemma}

Assuming Lemma \ref{lem:round},
we have a short proof of Proposition \ref{prop:coloring}, which together with Proposition~\ref{prop:decomposition} implies Theorem \ref{thm:vu}.
\begin{proof}[Proof of Proposition~\ref{prop:coloring} assuming Lemma~\ref{lem:round}]
Start with the empty coloring and weights
$w_1(v,c)=\frac1k\mathbf 1_{\{c\in L(v)\}}$ for
$v\in V(G)$ and $c\in\mathcal C$.
Since $\frac1k\le\frac{K_1}{\Delta}$, we have $P(1)$(i). For every
$v\in V(G)$, $T\in\cT_v$ and $c\in\mathcal C$, we have
$w_1(T,c)\le\frac{|T|}{k}\le d_1(T)$, so $\cE_1(T)=\varnothing$.
For $i=1,\ldots,I-1$, fix an outcome of round $i$ satisfying $P(i+1)$
as guaranteed by Lemma~\ref{lem:round}.

Let $G'$ be the graph induced by the uncolored vertices. Independently at
every $v\in V(G')$, choose $C_v=c$ with probability $w_I(v,c)$ for
$c\in L(v)$. Since $w_I(u,c)=0$ for $u\notin V(G')$ and $c\in\mathcal C$,
independence and Lemma~\ref{lem:consequences} give, for $v\in V(G')$,
\[
 \sum_{u\in N_{G'}(v)}\Prob(C_u=C_v)
 =\sum_{c\in L(v)}w_I(v,c)\sum_{u\in N_G(v)}w_I(u,c)
 =\overline d_I(v)\le2\eps<\frac18 .
\]
Lemma~\ref{lem:finish} gives a proper coloring of $G'$.
By $P(I)$, no neighbor of $v\in V(G')$ colored in rounds
$1,\ldots,I-1$ received a color $c$ with $w_I(v,c)>0$. Hence, the two colorings together form a proper $L$-coloring of $G$.
\end{proof}

\section{Proof of Lemma~\ref{lem:round}}\label{sec:roundproof}

Fix $1\le i<I$ and a partial coloring and weights satisfying $P(i)$.
We prove that with positive probability,
round $i$
of the algorithm in Section \ref{sec:nibble}
succeeds and
that
the resulting partial coloring and weights satisfy $P(i+1)$.
As discussed previously, for this it suffices to show that $P(i+1)$(i) and $P(i+1)$(ii) hold.

For $P(i+1)$(i), the main estimate is Lemma~\ref{lem:expected-list}.
For $P(i+1)$(ii), we must work harder, and we need several steps.
Consider a vertex $v \in V(G)$ and a set $T \in \mathcal T_v$.
For each color $c$,
we first define a quantity $Z_v(T,c)$ that gives an upper bound for $\sum_{u \in T}w^*(u,c)$.
Then, in Lemma \ref{lem:aux-mean},
we show that the expected value of $Z_v(T,c)$ is not too large.
Next, in Lemma \ref{lem:sum-variance},
we show that $\sum_{c \in \mathcal C} \Var Z_v(T,c) \leq \alpha_1 \Delta$. In Lemma~\ref{lem:aux-tail}, we use Chebyshev's inequality to bound
the expected number of colors $c\in\mathcal C$ for which $Z_v(T,c)>(1+\eta-2\eps^7)d_i(T)$.
When defining $Z_v(T,c)$, we ignore the effects of activations of certain vertices, which are determined by the graph $H_v$ from~\ref{d:omit},
so that we only consider activations with a small effect on the weight of $c$ in $T$.
We must ignore few enough activations so that $Z_v(T,c)$ is still a good approximation of $\sum_{u \in T}w^*(u,c)$
but also ignore enough activations
so that the variance of $Z_v(T,c)$ is small.
Our choice of the weights $q_{uz}$ and the graphs $H_v$ in Section \ref{sec:decomp}
allows us to strike a balance between these two goals.
We use the degree bound in~\ref{d:omit} in Lemma~\ref{lem:aux-mean}
and the other bound in~\ref{d:omit} in Lemma~\ref{lem:sum-variance}.
Finally, in Lemmas \ref{lem:expected-removed} and \ref{lem:remaining},
we show that
enough weight is lost at vertices in $T$ due to coloring, and in Lemma~\ref{lem:count}, we combine these estimates to show that
$w_{i+1}(T,c)$ is small enough for most colors and
$P(i+1)$(ii) holds.

\subsection{Definitions and useful estimates}

\begin{definition}
    We use the following notation.
    \begin{itemize}
    \item 
    For $c\in\mathcal C$, we write $A_c$ for the set of vertices in $G$ that activate $c$ during round $i$.
    \item For $c\in\mathcal C$ and $S\subseteq V(G)$, write $w^*(S,c)=\sum_{u\in S}w^*(u,c)$.
    \item Given a vertex $v \in V(G)$, a set $T \in \mathcal T_v$ and a color $c\in\mathcal C$, we write $T_c$ for the set of vertices $u\in T$ with $w_i(u,c) > 0$.
    \end{itemize}
\end{definition}

\begin{lemma}\label{lem:expected-provisional}
Let $u\in V(G)$ and $c\in\mathcal C$. Then,
\begin{enumerate}
    \item
$
 \sum_{z\in N_J(u)}|\beta_{uz}|\le3\Delta$.
\item For each $z \in N_J(u)$,
$ |\lambda_{zc}\beta_{uz}|\le\frac{\eps^2 K_i}{\Delta}$.
\item For each $z \in N_J(u)$,
$1+\beta_{uz}\xi_{zc}\ge0$, and hence $w'(u,c) \geq 0$.
\item
$\E w'(u,c)=w_i(u,c)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), we observe that by~\ref{d:coefficients},
\[
 \sum_{z\in N_J(u)}|\beta_{uz}|=\deg_G(u)+\sum_{z\in V(G)}q_{uz}\le3\Delta.
\]
For (2), take $z
\in N_J(u)$. Then, we have $-1\le\beta_{uz}\le\eps^{-3}$ and $0\le\lambda_{zc}=\eps^5w_i(z,c)\le\frac{\eps^5K_i}{\Delta}$ by $P(i)$(i).
For (3), again take $z\in N_J(u)$.
Recall that $\xi_{zc}$ takes values $1$ and $-\lambda_{zc}$.
We have $1+\beta_{uz}\ge0$ and
$1-\lambda_{zc}\beta_{uz}\ge 1-\frac{\eps^2K_i}{\Delta}>0$, so  $1+\beta_{uz}\xi_{zc}\ge0$.
Then, $w'(u,c)$ is a product of nonnegative values, so $w'(u,c)\ge0$, and (3) holds.
Finally, by~\ref{w:prod} and Lemma~\ref{lem:xi-moments} with $S=N_J(u)$,
\[
 \E w'(u,c)=w_i(u,c)\E\left[\prod_{z\in N_J(u)}(1+\beta_{uz}\xi_{zc})\right]=w_i(u,c).\qedhere
\]
\end{proof}

\subsection{List weights}
In the following lemma, we show that with high probability, a given uncolored vertex does not lose too much weight in its list before its weights are normalized.

\begin{lemma}\label{lem:expected-list}
Let $v\in V(G)$ be uncolored at the start of round $i$. Then,
\[
 \Prob\bigl(\ell_i^*(v)<1-\eps^8\bigr)\le\exp(-\Omega(\Delta)).
\]
\end{lemma}
\begin{proof}
Fix $c\in L(v)$. We first bound $\E[w'(v,c)-w^*(v,c)]$ in terms of $\E[w'(v,c)^2]$.
By~\ref{w:trunc}, $w^*(v,c)=w'(v,c)$ if $w'(v,c)\le\frac{K_{i+1}}{2\Delta}$.
If $w'(v,c)>\frac{K_{i+1}}{2\Delta}$, then $w'(v,c)\le\frac{2\Delta}{K_{i+1}}w'(v,c)^2$.
Hence, by Lemma~\ref{lem:expected-provisional},
\[
 0\le w_i(v,c)-\E w^*(v,c)
 =\E[w'(v,c)-w^*(v,c)]
 \le\frac{2\Delta}{K_{i+1}}\E[w'(v,c)^2].
\]
Applying Lemma~\ref{lem:xi-moments} with $u=y=v$ and $S=R=N_J(v)$, followed by $1+x\le e^x$ and Lemma~\ref{lem:expected-provisional}(1)--(2), we obtain
\begin{align*}
 \E[w'(v,c)^2]
 &= w_i(v,c)^2\prod_{z\in N_J(v)}(1+\lambda_{zc}\beta_{vz}^2)\\
 &\le w_i(v,c)^2\exp\left(\frac{\eps^2 K_i}{\Delta}
    \sum_{z\in N_J(v)}|\beta_{vz}|\right)\le \frac{K_i}{\Delta}e^{3\eps^2K_i}w_i(v,c)
 \le \frac{\sqrt{K_{i+1}}}{\Delta}w_i(v,c).
\end{align*}
Thus,
\[
 0\le w_i(v,c)-\E w^*(v,c)
 \le\frac{2}{\sqrt{K_{i+1}}}w_i(v,c)
 \le\frac12\eps^8w_i(v,c).
\]
Since $w^*(v,c)=0$ whenever $w_i(v,c)=0$, we obtain for all $v\in V(G)$ and $c\in\mathcal C$
\begin{equation}\label{eq:expected-entry}
 \left(1-\frac12\eps^8\right)w_i(v,c)\le\E w^*(v,c)\le w_i(v,c).
\end{equation}

By~\ref{w:trunc} and linearity of expectation,
\[
 \ell_i^*(v)=\sum_{c\in L(v)}w^*(v,c),\text{ and }
 \E\ell_i^*(v)=\sum_{c\in L(v)}\E w^*(v,c).
\]
Since $\sum_{c\in L(v)}w_i(v,c)=1$ by $P(i)$(i), \eqref{eq:expected-entry} gives
\[
 1-\frac12\eps^8
 =\left(1-\frac12\eps^8\right)\sum_{c\in L(v)}w_i(v,c)
 \le\E\ell_i^*(v)
 \le\sum_{c\in L(v)}w_i(v,c)=1.
\]

For $c\in L(v)$, the weight $w^*(v,c)$ depends only on $A_c$ and belongs
to $\bigl[0,\frac{K_{i+1}}{2\Delta}\bigr]$ by~\ref{w:trunc}.
We define $\delta=\frac12\eps^8$ and observe that
$ (1-\delta)\E\ell_i^*(v)\ge 1-\eps^8$.
Thus,
as colors are activated independently,
applying Lemma~\ref{lem:chernoff} to
$\ell_i^*(v)=\sum_{c\in L(v)}w^*(v,c)$ gives
\begin{align*}
 \Prob\bigl(\ell_i^*(v)<1-\eps^8\bigr)
 &\le\Prob\bigl(\ell_i^*(v)<(1-\delta)\E\ell_i^*(v)\bigr)\le\exp\left(-\frac{\delta^2\Delta\,\E\ell_i^*(v)}{K_{i+1}}\right)
 =\exp(-\Omega(\Delta)).\qedhere
\end{align*}
\end{proof}

\subsection{The weight of a color removed due to coloring}\label{sec:transition}

In this subsection, we aim to estimate how much weight is removed from $w^*(T,c)$ for each $v \in V(G)$ and $T \in \mathcal T_v$ due to vertices in $T$ being colored, and we make this estimate as follows.

Fix $v\in V(G)$, $T\in\cT_v$ and $c\in\mathcal C$.
To apply Talagrand's inequality with the independent trials $A_\gamma$ for $\gamma\in\mathcal C\setminus\{c\}$, we restrict the number of vertices for which a single trial can certify an offer.
Let $R_c(T)$ be the set of vertices $u\in T$ offered at least one color $\gamma\in L(u)\setminus\{c\}$ with $|A_\gamma\cap T|\le2K_i$.
In a successful round every vertex of $R_c(T)$ is colored, so coloring removes at least $w^*(R_c(T),c)$ from the weight of $c$ on $T$.
We seek a lower bound on $w^*(R_c(T),c)$.
Observe that only vertices in $T_c$ contribute to $w^*(R_c(T),c)$, as $w^*(u,c)=0$ whenever $w_i(u,c)=0$, and that every vertex in $T_c$ is uncolored at the start of round $i$.

\begin{lemma}\label{lem:expected-removed}
Let $v\in V(G)$, $T\in\cT_v$ and $c\in\mathcal C$.
Then, for every $u\in T$ uncolored at the start of round $i$,
\[
 \Prob(u\in R_c(T))\ge\eta-\frac12\eps^8.
\]
\end{lemma}
\begin{proof}
Fix a vertex $u\in T$ uncolored at the start of round $i$.
If $u\notin R_c(T)$, then at least one of the following events occurs.
\begin{enumerate}
    \item $u$ activates no color other than $c$.
    \item $u$ activates some color $\gamma\in L(u)\setminus\{c\}$ for which $|A_\gamma\cap T|>2K_i$.
    \item $u$ activates some color $\gamma\in L(u)\setminus\{c\}$, and a neighbor of $u$ also activates $\gamma$.
\end{enumerate}
We estimate the probabilities of (1), (2) and (3) separately and then apply a union bound.

First, the probability that $u$ activates no color other than $c$ is
\[\prod_{\gamma\in L(u)\setminus\{c\}}\frac{1}{1+\lambda_{u\gamma}} \leq \frac{1}{1 + \sum_{\gamma \in L(u) \setminus \{c\} } \lambda_{u \gamma} }.\]
Since $\sum_{\gamma\in L(u)\setminus\{c\}}\lambda_{u\gamma}=\eta(1-w_i(u,c)) \geq \eta ( 1 - \frac{K_i}{\Delta} )$ and $\frac{K_i}{\Delta}\le\eta$ for sufficiently large $\Delta$, the probability of (1) is at most
\[
\frac{1}{1 + \eta(1 - \frac{K_i}{\Delta} ) } \leq 1 - \eta + 2\eta^2.
\]

Second, fix a color $\gamma\in L(u)\setminus\{c\}$. If $u$ activates $\gamma$ and $|A_\gamma\cap T|>2K_i$, then $|A_\gamma\cap(T\setminus\{u\})|>2K_i-1\ge K_i$.
By $P(i)$(i),
\[
 \E|A_\gamma\cap(T\setminus\{u\})|=\sum_{x\in T\setminus\{u\}}\frac{\lambda_{x\gamma}}{1+\lambda_{x\gamma}}\le\eta w_i(T,\gamma)\le\eta K_i.
\]
By the independence of activations, Markov's inequality gives
\[
 \Prob\bigl(u\in A_\gamma,\,|A_\gamma\cap T|>2K_i\bigr)\le\Prob(u\in A_\gamma)\Prob\bigl(|A_\gamma\cap(T\setminus\{u\})|>K_i\bigr)\le\eta\lambda_{u\gamma}.
\]
Thus, by the union bound, the probability of (2) is at most
\[
 \sum_{\gamma\in L(u)\setminus\{c\}}\eta\lambda_{u\gamma}=\eta^2(1-w_i(u,c))\le\eta^2.
\]

Third, for every $\gamma\in L(u)\setminus\{c\}$ and $y\in N_G(u)$, the probability that $u$ and $y$ both activate $\gamma$ is
\[
 \Prob(u,y\in A_\gamma)=\frac{\lambda_{u\gamma}}{1+\lambda_{u\gamma}}\frac{\lambda_{y\gamma}}{1+\lambda_{y\gamma}}\le\lambda_{u\gamma}\lambda_{y\gamma}.
\]
Hence, by the union bound and Lemma~\ref{lem:consequences}, the probability of (3) is at most
\[
 \sum_{\gamma\in L(u)\setminus\{c\}}\sum_{y\in N_G(u)}\lambda_{u\gamma}\lambda_{y\gamma}\le\eta^2\sum_{\gamma\in L(u)}w_i(u,\gamma)w_i(N_G(u),\gamma)=\eta^2\overline d_i(u)\le\frac{2\eta^2}{\eps}.
\]

Taking a union bound over (1), (2) and (3) and using $\eta=\eps^5$, we obtain
\[
 \Prob(u\notin R_c(T))\le 1-\eta+2\eta^2+\eta^2+\frac{2\eta^2}{\eps}\le1-\eta+\frac12\eps^8.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:remaining}
Let $v\in V(G)$ and $T\in\cT_v$. Then, with probability at least $1-\exp(-\Omega(\Delta))$, every color $c\in\mathcal C$ satisfies
\[
 w^*(R_c(T),c)\ge(\eta-\eps^8)w^*(T,c)-\eps^{10}.
\]
\end{lemma}
\begin{proof}
Fix $c\in\mathcal C$.
We condition on the set $A_c$ 
of vertices that activate $c$,
and hence we assume that  $w^*(u,c)$ 
is fixed
for every $u\in T$.
Note that even after conditioning on $A_c$,
the joint distribution of the random sets $A_\gamma$ for $\gamma\in\mathcal C\setminus\{c\}$ is unchanged.
By Lemma~\ref{lem:expected-removed},
\[
 \E[w^*(R_c(T),c)\mid A_c]=\sum_{u\in T_c}w^*(u,c)\Prob(u\in R_c(T))\ge\left(\eta-\frac12\eps^8\right)w^*(T,c).
\]

We aim to use Talagrand's inequality (Lemma \ref{lem:talagrand}).
We let $\mathcal I =  \mathcal C \setminus \{c\}$ index the set $\{A_{\gamma} : \gamma \in \mathcal I \}$ of independent trials.
We observe that $X:=w^*(R_c(T),c)$ is a bounded nonnegative random variable that is determined entirely by the trials $A_{\gamma}$.
Given an outcome $\omega$ of our trials, for each $\gamma \in \mathcal I$,
if $|A_{\gamma} \cap T| > 2K_i$, then we assign a value $a_{\gamma}(\omega) = 0$ to the trial $A_{\gamma}$. 
Otherwise, we
assign a value $a_{\gamma}(\omega) = \sum w^*(u,c)$, where the sum runs over all $u \in T$ for which $\gamma$ is the first color in $\mathcal I$ offered to $u$ with $|A_{\gamma} \cap T| \leq 2K_i$.
We observe that for each $\gamma \in \mathcal I$, we have
\[
a_{\gamma}(\omega) \leq 2K_i \cdot \frac{K_{i+1}}{2\Delta}  = \frac{K_i K_{i+1}}{\Delta} =: \psi.
\]
Furthermore,
the sums defining the values $a_{\gamma}(\omega)$ run over disjoint subsets of $R_c(T)$, so $\sum_{\gamma \in \mathcal I} a_{\gamma}(\omega) \leq w^*(R_c(T),c) = X(\omega)$.
Additionally, for each other outcome $\omega'$ of our trials,
the new weight $X(\omega')$ of $R_c(T)$
under $\omega'$ 
is at least the amount contributed to the
original weight $X(\omega)$ of $R_c(T)$
by trials $A_{\gamma}$ for which $A_{\gamma}(\omega) = A_{\gamma}(\omega')$.
Thus, 
\[
X(\omega') \geq X(\omega) - \sum_{\substack{\gamma \in \mathcal I \\ A_{\gamma}(\omega) \neq A_{\gamma}(\omega')}} a_{\gamma}(\omega),
\]
and hence $X = w^*(R_c(T),c)$ is $(1,\psi)$-observable.

Let $\tau=\frac12\eps^{10}$. Since $w^*(R_c(T),c)\le w^*(T,c)\le\frac{K_{i+1}}{2}$ and $\psi=\frac{K_iK_{i+1}}{\Delta}$, Lemma~\ref{lem:talagrand} gives
\[
 \Prob\left(w^*(R_c(T),c)<\left(\eta-\frac12\eps^8\right)w^*(T,c)-\frac12\eps^{10}\,\middle|\,A_c\right)\le\exp\left(-\Omega\left(\frac{\tau}{\psi}\right)\right)=\exp(-\Omega(\Delta)).
\]

For $c\notin\bigcup_{u\in T}L(u)$, we have $w^*(T,c)=w^*(R_c(T),c)=0$. Thus, by the law of total probability and the union bound,
\[
 \Prob\bigl(\exists\,c\in\mathcal C:w^*(R_c(T),c)<(\eta-\eps^8)w^*(T,c)-\eps^{10}\bigr)\le k|T|\exp(-\Omega(\Delta))=\exp(-\Omega(\Delta)).\qedhere
\]
\end{proof}

\subsection{The weight of a color before coloring}\label{sec:individual}

In this subsection, we establish upper bounds for the quantities $w^*(T,c)$
for vertices $v \in V(G)$ and $T \in \mathcal T_v$.

The following parameters $Z_v(u,c)$ and $Z_v(T,c)$ are upper bounds for $w^*(u,c)$ and $w^*(T,c)$, respectively,
that are easier to concentrate.
\begin{definition}\label{def:aux-weights}
Fix $v\in V(G)$ and $T\in\cT_v$. For $c\in\mathcal C$ and $u\in T$, define
\[
 Z_v(u,c)=w_i(u,c)\prod_{z\in N_{H_v}(u)}(1+\lambda_{zc})
                \prod_{z\in N_{J-H_v}(u)}(1+\beta_{uz}\xi_{zc}),
 \qquad Z_v(T,c)=\sum_{u\in T}Z_v(u,c).
\]
\end{definition}

Recall that for $z\in N_{H_v}(u)$, we have $\beta_{uz}=-1$. Thus, $1+\beta_{uz}\xi_{zc}$ equals $0$ if $z$ activates $c$ and $1+\lambda_{zc}$ otherwise.
Hence, we obtain $Z_v(u,c)$ from $w'(u,c)$ by ignoring activations of $c$ at
vertices in $N_{H_v}(u)$. In particular,
\[
 w'(u,c)=Z_v(u,c)\,\mathbf 1_{\{A_c\cap N_{H_v}(u)=\varnothing\}}.
\]
Consequently,
\[
 w^*(T,c)=\sum_{u\in T}w^*(u,c)
 \le\sum_{u\in T}w'(u,c)
 \le\sum_{u\in T}Z_v(u,c)=Z_v(T,c).
\]

\begin{lemma}\label{lem:aux-mean}
Let $v\in V(G)$ and $T\in\cT_v$. Then, for all but at most $\frac{K_{i+1}}{\eps^8}\alpha_i\Delta$ colors $c\in\mathcal C$, we have
\[
 \E Z_v(T,c)\le(1+\eta-3\eps^7+\eta^2)w_i(T,c)+\frac12\eps^8.
\]
\end{lemma}
\begin{proof}
Fix $c\in\mathcal C$.
We estimate $\E Z_v(T,c)$ using two separate sums:
\[\E Z_v(T,c)
 =\sum_{\substack{u\in T\\c\in\cE_i(N_{H_v}(u))}}\E Z_v(u,c)
   +\sum_{\substack{u\in T\\c\notin\cE_i(N_{H_v}(u))}}\E Z_v(u,c).\]

First, consider a vertex $u \in T$ for which $c\in\cE_i(N_{H_v}(u))$.
By Definition~\ref{def:aux-weights} and
the independence of $\xi_{zc}$ for $z\in N_{J-H_v}(u)$,
\begin{equation}
\label{eqn:EZuc-id}
 \E Z_v(u,c)
 =w_i(u,c)\prod_{z\in N_{H_v}(u)}(1+\lambda_{zc})
             \prod_{z\in N_{J-H_v}(u)}\E[1+\beta_{uz}\xi_{zc}]
 =w_i(u,c)\prod_{z\in N_{H_v}(u)}(1+\lambda_{zc}),
\end{equation}
where the last equality follows from Lemma~\ref{lem:xi-moments}.
Since $\lambda_{zc} = \eta w_i(z,c) \leq \frac{\eta K_i}{\Delta}$ by $P(i)$(i) and $|N_{H_v}(u)|\le\Delta$, we have
$\sum_{z\in N_{H_v}(u)}\lambda_{zc}\leq \eta K_i.$
Thus,
\eqref{eqn:EZuc-id} implies that
\begin{equation}\label{eq:aux-mean}
 \E Z_v(u,c)\le
 w_i(u,c) \exp \left ( \sum_{z \in N_{H_v}(u)} \lambda_{zc} \right )
 \le w_i(u,c) e^{\eta K_i}\le \frac{K_i e^{\eta K_i}}{\Delta} \leq \frac{K_{i+1}}{2\Delta}.
\end{equation}

Next, consider a vertex $u \in T$ for which  $c\notin\cE_i(N_{H_v}(u))$.
Then, we use the fact that
by
Lemma \ref{lem:consequences},
\[\sum_{z \in N_{H_v}(u)} \lambda_{zc} = \sum_{z \in N_{H_v}(u)} \eta w_i(z,c) = \eta w_i(N_{H_v}(u),c) \leq \eta d_i(N_{H_v}(u)) \leq \eta (1-3\eps^2).\]
Thus,
\eqref{eqn:EZuc-id} implies that
\begin{equation}
\label{eqn:EZu-2}
 \E Z_v(u,c)\le
 w_i(u,c) \exp \left ( \sum_{z \in N_{H_v}(u)} \lambda_{zc} \right )
 \le w_i(u,c) e^{\eta (1 - 3 \eps^2) }\le   (1+\eta-3\eps^7+\eta^2)w_i(u,c),
\end{equation}
where the last inequality follows from the fact that $e^x \leq 1+x+x^2$ for $x \in [0,1]$.
Substituting \eqref{eq:aux-mean} and \eqref{eqn:EZu-2} into the two sums above, we obtain
\begin{align*}
 \E Z_v(T,c) \le \frac{K_{i+1}}{2\Delta}\bigl|\{u\in T:c\in\cE_i(N_{H_v}(u))\}\bigr| + (1+\eta-3\eps^7+\eta^2)w_i(T,c).
\end{align*}

Finally, we show that
$\bigl|\{u\in T:c\in\cE_i(N_{H_v}(u))\}\bigr| $
is small for most colors $c \in \mathcal C$.
As $T \subseteq N_G(v)$, we have $N_{H_v}(u)\in\cT_u$.
Hence, by $P(i)$(ii),
\[
 \sum_{c\in\mathcal C}\bigl|\{u\in T:c\in\cE_i(N_{H_v}(u))\}\bigr|
 =\sum_{u\in T}|\cE_i(N_{H_v}(u))|\le\alpha_i\Delta|T|\le\alpha_i\Delta^2.
\]
Thus, at most $\frac{K_{i+1}}{\eps^8}\alpha_i\Delta$ colors $c\in\mathcal C$ satisfy
\[
 \bigl|\{u\in T:c\in\cE_i(N_{H_v}(u))\}\bigr|>\frac{\eps^8\Delta}{K_{i+1}}.
\]
For every other color $c\in\mathcal C$, we obtain $\E Z_v(T,c)\le(1+\eta-3\eps^7+\eta^2)w_i(T,c)+\frac12\eps^8$.
\end{proof}

\begin{lemma}\label{lem:sum-variance}
Let $v\in V(G)$ and $T\in\cT_v$. Then,
\[
 \sum_{c\in\mathcal C}\Var Z_v(T,c)\le\alpha_1\Delta.
\]
\end{lemma}
\begin{proof}
We first fix a color $c\in\mathcal C$. 
As $Z_v(u,c) = 0$ whenever $w_i(u,c)=0$,
we observe that 
$Z_v(T,c)=\sum_{u\in T_c}Z_v(u,c)$
and
 $
 \Var Z_v(T,c)=\sum_{u,y\in T_c}\operatorname{Cov}(Z_v(u,c),Z_v(y,c))$.
Fix $u,y\in T_c$,
and write $F=J-H_v$. By Definition~\ref{def:aux-weights} and the calculation in~\eqref{eqn:EZuc-id}, for $x\in\{u,y\}$ we have
\[
 Z_v(x,c)=\E Z_v(x,c)\prod_{z\in N_F(x)}(1+\beta_{xz}\xi_{zc}).
\]
To compute $\E[Z_v(u,c)Z_v(y,c)]$, we apply Lemma~\ref{lem:xi-moments} with $S=N_F(u)$ and $R=N_F(y)$. Subtracting $\E Z_v(u,c)\,\E Z_v(y,c)$ gives
\begin{align*}
 \operatorname{Cov}(Z_v(u,c),Z_v(y,c))&=\E Z_v(u,c)\,\E Z_v(y,c)\left(\prod_{z\in N_F(u)\cap N_F(y)}(1+\lambda_{zc}\beta_{uz}\beta_{yz})-1\right) \\
 & \leq \E Z_v(u,c)\,\E Z_v(y,c)\left ( \exp \left(\sum_{z\in N_F(u)\cap N_F(y)} \lambda_{zc}\beta_{uz}\beta_{yz} \right)-1\right).
\end{align*}
Note that the application of $1+x \leq e^x$ in each factor to obtain the last inequality is valid, as 
for $z\in N_F(u)\cap N_F(y)$, Lemmas~\ref{lem:xi-moments} and~\ref{lem:expected-provisional}(3) give
$
  1+\lambda_{zc}\beta_{uz}\beta_{yz}=\E[(1+\beta_{uz}\xi_{zc})(1+\beta_{yz}\xi_{zc})]\ge0,
 $
 so no factor in the product is negative.

By Lemma~\ref{lem:expected-provisional}(2),
$|\lambda_{zc}\beta_{uz}|\le\frac{\eps^2 K_i}{\Delta}$ for each $z\in N_F(u)$.
As $\sum_{z\in N_F(y)}|\beta_{yz}| \leq 3\Delta$ by Lemma~\ref{lem:expected-provisional}(1), 
\[
 s_{uy}:=\left|\sum_{z\in N_F(u)\cap N_F(y)}\lambda_{zc}\beta_{uz}\beta_{yz}\right|\le\frac{\eps^2 K_i}{\Delta}\sum_{z\in N_F(y)}|\beta_{yz}| <  \frac 12 K_i.
\]
For $x\le K_i$, we have $e^x\le1+e^{K_i}|x|\le1+K_I|x|$.
Therefore,
\[
 \operatorname{Cov}(Z_v(u,c),Z_v(y,c)) \leq  \E Z_v(u,c)\,\E Z_v(y,c)  K_I 
 s_{uy}.
\]
Furthermore, by the calculation in~\eqref{eq:aux-mean}, $\E Z_v(u,c)$ and $\E Z_v(y,c)$ are both at most $\frac{K_I}{\Delta}$. Thus, \[
 \operatorname{Cov}(Z_v(u,c),Z_v(y,c))\le\frac{K_I^3}{\Delta^2} s_{uy},\]
 and hence 
 \[
\operatorname{Var}Z_v(T,c) \leq \frac{K_I^3}{\Delta^2}\sum_{u,y \in T_c}  s_{uy} = \frac{K_I^3}{\Delta^2} \sum_{u \in T_c}  \sum_{y \in T_c} \left|\sum_{z\in N_F(u)\cap N_F(y)}\lambda_{zc}\beta_{uz}\beta_{yz}\right|.
 \]

For $z\in N_F(u)$, let $a_z=\lambda_{zc}\beta_{uz}$, and let $a_z=0$ for $z\in V(G)\setminus N_F(u)$.
Since $\lambda_{zc}=\eta w_i(z,c)\le\frac{\eta K_i}{\Delta}$ by $P(i)$(i), Lemma~\ref{lem:expected-provisional}(1)--(2) gives
\[
 |a_z|\le\frac{K_i}{\Delta}\quad(z\in V(G)),\qquad
 \sum_{z\in V(G)}|a_z|\le\frac{\eta K_i}{\Delta}\sum_{z\in N_F(u)}|\beta_{uz}|\le3\eta K_i < K_i.
\]
Since $T_c \subseteq N_G(v)$, Corollary~\ref{cor:weighted-d2} with $K=K_i$ gives
\[
 \sum_{y\in T_c}s_{uy}
 =\sum_{y\in T_c}\left|\sum_{z\in N_F(y)}a_z\beta_{yz}\right|\le2K_i\kappa\Delta< K_I\kappa \Delta.
\]
Hence, 
$\Var Z_v(T,c) \leq \frac{K_I^4 \kappa }{\Delta} |T_c|$.
Summing over all colors $c$ and using that $w_i(u,c)>0$ only if $c\in L(u)$, we obtain
\[
 \sum_{c\in\mathcal C}\Var Z_v(T,c) \leq \frac{K_I^4 \kappa}{\Delta} \sum_{c \in \mathcal C} |T_c|\le \frac{K_I^4 \kappa}{\Delta} |T| k < 2K_I^4 \kappa \Delta < \alpha_1 \Delta.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:aux-tail}
Let $v\in V(G)$ and $T\in\cT_v$. Then,
\[
 \sum_{c\in\mathcal C}\Prob\bigl(Z_v(T,c)>(1+\eta-2\eps^7)d_i(T)\bigr)\le K_I^2\alpha_i\Delta.
\]
\end{lemma}
\begin{proof}
By $P(i)$(ii), $|\cE_i(T)|\le\alpha_i\Delta$.
For $c\in\mathcal C\setminus\cE_i(T)$, we have $w_i(T,c)\le d_i(T)$. Thus, by Lemma~\ref{lem:aux-mean}, all but at most $\frac{K_{i+1}}{\eps^8}\alpha_i\Delta$ colors $c\in\mathcal C\setminus\cE_i(T)$ satisfy
\begin{equation}
\label{eqn:ez}
 \E Z_v(T,c)\le(1+\eta-3\eps^7+\eta^2)d_i(T)+\frac12\eps^8.
\end{equation}

Fix $c\in\mathcal C\setminus\cE_i(T)$ satisfying~\eqref{eqn:ez}.
Since $d_i(T)\ge\eps$ and $\eta=\eps^5$,
\[
 (1+\eta-2\eps^7)d_i(T)-\E Z_v(T,c)
 \ge(\eps^7-\eta^2)d_i(T)-\frac12\eps^8\ge\frac14\eps^8.
\]
Thus, by Chebyshev's inequality,
\[
 \Prob\bigl(Z_v(T,c)>(1+\eta-2\eps^7)d_i(T)\bigr)
 \le\Prob\left(Z_v(T,c)-\E Z_v(T,c)>\frac14\eps^8\right)
 \le\frac{16}{\eps^{16}}\Var Z_v(T,c).
\]

For $c\in\cE_i(T)$ and for $c\in\mathcal C\setminus\cE_i(T)$ failing~\eqref{eqn:ez}, we use $\Prob\bigl(Z_v(T,c)>(1+\eta-2\eps^7)d_i(T)\bigr)\le1$.
Hence, by Lemma~\ref{lem:sum-variance} and $\alpha_1\le\alpha_i$,
\begin{align*}
 \sum_{c\in\mathcal C}\Prob\bigl(Z_v(T,c)>(1+\eta-2\eps^7)d_i(T)\bigr)
 &\le|\cE_i(T)|+\frac{K_{i+1}}{\eps^8}\alpha_i\Delta+\frac{16}{\eps^{16}}\sum_{c\in\mathcal C}\Var Z_v(T,c)\\
 &\le\left(1+\frac{K_{i+1}}{\eps^8}+\frac{16}{\eps^{16}}\right)\alpha_i\Delta
 \le K_I^2\alpha_i\Delta.\qedhere
\end{align*}
\end{proof}

\subsection{The weight of a color after coloring}

In this subsection, we combine the estimates from the previous two subsections to show that, for most colors $c$, the weight remaining on $T$ after coloring is at most $(1-\eps^8)d_{i+1}(T)$. We then prove Lemma~\ref{lem:round}.

\begin{lemma}\label{lem:count}
Let $v\in V(G)$ and $T\in\cT_v$. Then, with probability at least $1-\exp(-\Omega(\Delta))$, at most $\alpha_{i+1}\Delta$ colors $c\in\mathcal C$ satisfy
\begin{equation}\label{eq:weight-after-offers}
 w^*(T \setminus R_c(T),c)>(1-\eps^8)d_{i+1}(T).
\end{equation}
\end{lemma}
\begin{proof}
Recall that by 
Lemma \ref{lem:remaining},
with probability at least $1-\exp(-\Omega(\Delta))$, every color
$c\in\mathcal C$ satisfies $w^*(R_c(T),c)\ge(\eta-\eps^8)w^*(T,c)-\eps^{10}$.
If $c$ satisfies the lower bound on $w^*(R_c(T),c)$
and $w^*(T,c)\le(1+\eta-2\eps^7)d_i(T)$, then
\begin{align*}
 w^*(T,c)-w^*(R_c(T),c)
 &\le (1-\eta+\eps^8)w^*(T,c)+\eps^{10}\\
 &\le (1-\eta+\eps^8)(1+\eta-2\eps^7)d_i(T)+\eps^{10}\\
 &\le (1-2\eps^7+2\eps^8)d_i(T)\\
 &\le (1-\eps^8)(1-\eps^7)d_i(T)\le (1-\eps^8)d_{i+1}(T).
\end{align*}
Thus, since $w^*(T,c)\le Z_v(T,c)$, with probability at least $1-\exp(-\Omega(\Delta))$, every color $c\in\mathcal C$ satisfying~\eqref{eq:weight-after-offers} also satisfies
\[
 Z_v(T,c)>(1+\eta-2\eps^7)d_i(T).
\]
By Lemma~\ref{lem:aux-tail}, the expected number of colors $c\in\mathcal C$ satisfying the latter inequality is at most
\[
 K_I^2\alpha_i\Delta\le\eps\alpha_{i+1}\Delta,
\]
since $\alpha_i=\alpha_{i+1}^2$ and $\alpha_{i+1}K_I^2\le\alpha_IK_I^2\le\eps$.
Since $Z_v(T,c)$ depends only on $A_c$, the random variables $Z_v(T,c)$ for $c\in\mathcal C$ are independent.
Hence, since $2e\eps<1$, the Chernoff bound (Lemma~\ref{lem:chernoff}) gives
\[
 \Prob\bigl(\bigl|\{c\in\mathcal C:Z_v(T,c)>(1+\eta-2\eps^7)d_i(T)\}\bigr|>\alpha_{i+1}\Delta\bigr)
 \le 2^{-\alpha_{i+1}\Delta}.
\]
The result follows by the union bound.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:round}]
For $v\in V(G)$, let $\mathcal B_v$ be the event that at least one
of the following conditions fails.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $v$ was uncolored at the start of round $i$, then
$\ell_i^*(v)\ge1-\eps^8$.
\item For every $T\in\cT_v$, at most $\alpha_{i+1}\Delta$ colors $c\in\mathcal C$ satisfy~\eqref{eq:weight-after-offers}.
\end{enumerate}
Since $|\cT_v|\le\Delta+1$, the union bound and Lemmas~\ref{lem:expected-list} and~\ref{lem:count} give
\[
 \Prob(\mathcal B_v)\le(\Delta+2)\exp(-\Omega(\Delta))=\exp(-\Omega(\Delta)).
\]

For $u\in V(G)$ and $c\in\mathcal C$, the set
$A_c\cap(\{u\}\cup N_J(u))$ determines $w^*(u,c)$ and whether $u$
receives an offer of $c$. Since $T\subseteq N_G(v)$ for all $T\in\cT_v$,
the activations within distance $2$ of $v$ in $J$ determine
$\ell_i^*(v)$, $w^*(T,c)$ and $w^*(R_c(T),c)$ for all $T\in\cT_v$ and $c\in\mathcal C$.
Consequently, $\mathcal B_v$ is mutually independent 
of the family of
events
$\mathcal B_u$ with $u$ at distance greater than $4$ from $v$ in $J$.
By~\ref{d:coefficients}, $\Delta(J)\le\Delta+\Delta^2$,
so we may take $d=\sum_{j=1}^4(\Delta+\Delta^2)^j=O(\Delta^8)$ in
Lemma~\ref{lem:lll}. Thus, we have
$e(d+1)\max_{v\in V(G)}\Prob(\mathcal B_v)\le1$,
and with positive probability none of the events $\mathcal B_v$ occurs.

Fix an outcome in which (i) and (ii) hold for every $v\in V(G)$.
By (i), $\ell_i^*(v)\ge1-\eps^8$ for every $v \in V(G)$ uncolored at the
start of the round, and the round thus
succeeds. By~\ref{w:trunc} and~\ref{w:normalization},
at every vertex $v$ left uncolored,
\[
 \sum_{c\in L(v)}w_{i+1}(v,c)=1, \text{ and }
 w_{i+1}(v,c)\le\frac{K_{i+1}}{2(1-\eps^8)\Delta}
 \le\frac{K_{i+1}}{\Delta} \text{ for each $c \in \mathcal C$}.
\]
Thus, $P(i+1)$(i) holds.

To prove $P(i+1)$(ii), fix $v\in V(G)$, $T\in\cT_v$ and $c\in\cE_{i+1}(T)$.
Every $u\in R_c(T)$ receives a color, so $w_{i+1}(u,c)=0$.
For $u\in T\setminus R_c(T)$, (i) and~\ref{w:normalization} give
$(1-\eps^8)w_{i+1}(u,c)\le w^*(u,c)$. Hence,
\[
 (1-\eps^8)d_{i+1}(T)<(1-\eps^8)w_{i+1}(T,c)
 \le\sum_{u\in T\setminus R_c(T)}w^*(u,c)=w^*(T \setminus R_c(T),c).
\]
Every $c\in\cE_{i+1}(T)$ therefore satisfies~\eqref{eq:weight-after-offers}. By (ii), $|\cE_{i+1}(T)|\le\alpha_{i+1}\Delta$.
Thus, $P(i+1)$ holds.
\end{proof}

\section{Proofs of Theorems~\ref{thm:adjacent} and~\ref{thm:unions}}\label{sec:applications}

Fix $\eps>0$ sufficiently small and choose $\delta$ as in Proposition~\ref{prop:decomposition} with $s=2$.
Let $G$ have maximum degree at most $\Delta$, where $\Delta$ is sufficiently large.
By Propositions~\ref{prop:decomposition} and~\ref{prop:coloring}, to prove $\chi_\ell(G)\le(\zeta+\eps)\Delta$ for $0\le\zeta\le1$, we need only find two distinct vertices of codegree at most $\zeta\Delta$ in every set of at least $\delta\Delta$ vertices.

\begin{proof}[Proof of Theorem~\ref{thm:adjacent}]
We first assume only that $G$ is $K_{1,r}$-free with $r=o(\Delta)$. Then, every independent set contained in the neighborhood of a vertex of $G$ has size at most $r-1$.
Fix $U\subseteq V(G)$ with $|U|\ge\delta\Delta$.
If $U$ contains an edge, its endpoints have codegree at most $\Delta_e(G)$.
Otherwise, fix $x\in U$. Since $U$ is independent, we have
\[
 \sum_{y\in U\setminus\{x\}}|N_G(x)\cap N_G(y)|
 =\sum_{z\in N_G(x)}|N_G(z)\cap(U\setminus\{x\})|\le (r-1)\Delta.
\]
Thus, some $y\in U\setminus\{x\}$ satisfies $|N_G(x)\cap N_G(y)|\le\frac{(r-1)\Delta}{|U|-1}\le\eps\Delta$.
Taking $\zeta\Delta=\max\{\Delta_e(G),\eps\Delta\}$ gives $\chi_\ell(G)\le\Delta_e(G)+2\eps\Delta$.
Since $\eps$ was arbitrary, we obtain $\chi_\ell(G)\le\Delta_e(G)+o(\Delta)$.

Now suppose $r$ is fixed.
Let $v$ be a vertex of degree $\Delta$. Every vertex in $N_G(v)$ has at most $\Delta_e(G)$ neighbors in $N_G(v)$.
A greedy coloring of the graph induced by $N_G(v)$ uses at most $\Delta_e(G)+1$ colors, and every color class has size at most $r-1$. Thus, $\Delta\le(r-1)(\Delta_e(G)+1)=O(\Delta_e(G))$.
Hence, $\chi_\ell(G)\le(1+o(1))\Delta_e(G)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unions}]
Let $G=\bigcup_{i=1}^m G_i$. Since every vertex belongs to at most $C$ of the graphs, we may take $\Delta=CD$.
Fix $U\subseteq V(G)$ with $|U|\ge\delta\Delta$ and let $x\in U$.
At most $\binom C2 b=o(D)$ other vertices belong to two or more of the graphs containing $x$.
Thus, we may choose $y\in U\setminus\{x\}$ such that at most one graph $G_i$ contains both $x$ and $y$.

At most $D$ common neighbors $z$ of $x$ and $y$ satisfy $xz,yz\in E(G_i)$ for the same $i$.
Every other common neighbor belongs to $V(G_i)\cap V(G_j)$ for some distinct $i,j$ with $x\in V(G_i)$ and $y\in V(G_j)$.
Since there are at most $C^2$ such ordered pairs $(i,j)$, we have $|N_G(x)\cap N_G(y)|\le D+C^2b$.
Taking $\zeta\Delta=\min\{\Delta,D+C^2b\}$ gives
\[
 \chi_\ell(G)\le D+C^2b+\eps CD.
\]
Since $C$ is fixed, $b=o(D)$ and $\eps$ was arbitrary, we obtain $\chi_\ell(G)\le D+o(D)$.
\end{proof}

\section*{Statement of AI use}
Working with GPT-6.2 Astra, the authors tried to combine ideas from their earlier paper ``Toward Vu's conjecture''~\cite{BDMW} (joint with Dhawan and Wigal) with a weighted version of the nibble method, inspired by the work of Bonamy, Delcourt, Lang, and Postle~\cite{BDLP}. The weights give the nibble method a lot more flexibility. In this method, the graph is colored in many small random rounds, and each vertex assigns a weight to every color on its list, which we can think of as the probability of choosing that color. In the basic version, when a vertex tries a color, the weight of that color becomes zero at its neighbors. When it does not, the weight at its neighbors is raised slightly, so that the weight at each vertex stays the same on average.

For this method to work, we need to control the variance of the total weight of a color on each neighborhood. This is difficult where the graph is dense, because there a single random choice can remove a color from a large part of a neighborhood at once. After several unsuccessful attempts working with GPT, the authors suggested taking out dense subgraphs one at a time, before the coloring starts, and controlling the contribution of each of them to the variance separately. To do this, GPT suggested one of the key ideas: when a vertex tries a color, the weight of that color should be updated not only at its neighbors, but also at its nonneighbors in the dense subgraph. At these nonneighbors the weight is raised, by a factor chosen in advance for each nonadjacent pair, to balance the loss at the neighbors. This largely cancels the contribution of the dense subgraph to the variance. If a dense subgraph is almost complete, it has too few nonadjacent pairs to balance the loss in this way. In that case, we work with an upper bound for the weights of the colors; a similar idea was used in our earlier paper~\cite{BDMW}. At each vertex we assume the worst case, in which none of its neighbors in the subgraph tries the color (if one of them did, the weight would become zero). Since this assumption is fixed, the random choices of these neighbors do not contribute to the variance of the upper bound. The price is that we overestimate the weights, by an amount that grows with the number of these neighbors. But by the assumption on common neighbors, each vertex has at most about $\zeta\Delta$ neighbors in an almost complete subgraph, which is slightly less than the number of colors on each list, and this makes the price affordable. Once the dense subgraphs have been taken out, the remaining edges contribute little to the variance, and the coloring proceeds in rounds, as in our earlier paper~\cite{BDMW}.

After an initial draft was produced by GPT, the authors significantly simplified the proof and reorganized the paper, which became much shorter as a result. They also removed unnecessary variables, split up lemmas, restructured the arguments so that they are easier to follow, and polished the draft with the help of Claude. The authors wrote significant parts of the paper themselves, including the proof overview and Section~\ref{sec:roundproof}, which contains the bulk of the technical content of the paper.


\begin{thebibliography}{99}
\bibitem{AjtaiKS} M.~Ajtai, J.~Koml\'os, and E.~Szemer\'edi, A note on Ramsey numbers, \emph{J. Combin. Theory Ser. A} \textbf{29} (1980), 354--360.
\bibitem{AjtaiKS81} M.~Ajtai, J.~Koml\'os, and E.~Szemer\'edi, A dense infinite Sidon sequence, \emph{European J. Combin.} \textbf{2} (1981), 1--11.
\bibitem{AlonKS} N.~Alon, M.~Krivelevich, and B.~Sudakov, Coloring graphs with sparse neighborhoods, \emph{J. Combin. Theory Ser. B} \textbf{77} (1999), 73--82.
\bibitem{AlonSpencer} N.~Alon and J.~H.~Spencer, \emph{The Probabilistic Method}, 4th ed., Wiley, 2016.
\bibitem{AlonStav} N.~Alon and U.~Stav, The maximum edit distance from hereditary graph properties, \emph{J. Combin. Theory Ser. B} \textbf{98} (2008), 672--697.
\bibitem{BDLP} M.~Bonamy, M.~Delcourt, R.~Lang, and L.~Postle, Edge-colouring graphs with local list sizes, \emph{J. Combin. Theory Ser. B} \textbf{165} (2024), 68--96.
\bibitem{BDMW} P.~Bradshaw, A.~Dhawan, A.~Methuku, and M.~C.~Wigal, \emph{Toward Vu's conjecture}, \href{https://arxiv.org/abs/2508.16818}{arXiv:2508.16818}.
\bibitem{CJMS} M.~Campos, M.~Jenssen, M.~Michelen, and J.~Sahasrabudhe, \emph{A new lower bound for sphere packing}, arXiv:2312.10026.
\bibitem{CKRZ} L.~Cook, R.~J.~Kang, E.~Robinson, and G.~Zwaneveld, \emph{Vu's conjecture holds for claw-free graphs}, arXiv:2510.15553.
\bibitem{DP} M.~Delcourt and L.~Postle, \href{https://doi.org/10.1112/jlms.70660}{Finding an almost perfect matching in a hypergraph avoiding forbidden submatchings}, \emph{J. Lond. Math. Soc.} \textbf{114} (2026), no.~2, e70660.
\bibitem{DubhashiPanconesi} D.~P.~Dubhashi and A.~Panconesi, \emph{Concentration of Measure for the Analysis of Randomized Algorithms}, Cambridge University Press, 2009.
\bibitem{Erdos79} P.~Erd\H{o}s, Problems and results in graph theory and combinatorial analysis, in \emph{Graph Theory and Related Topics} (Proc. Conf., Univ. Waterloo, Waterloo, Ont., 1977), Academic Press, New York--London, 1979, pp.~153--163.
\bibitem{HJK} E.~Hurley, R.~de Joannis de Verclos, and R.~J.~Kang, An improved procedure for colouring graphs of bounded local density, \emph{Adv. Comb.} (2022), Paper No.~7, 33 pp.
\bibitem{Johansson} A.~Johansson, \emph{Asymptotic choice number for triangle free graphs}, DIMACS Technical Report, 1996.
\bibitem{Kahn} J.~Kahn, Asymptotically good list-colorings, \emph{J. Combin. Theory Ser. A} \textbf{73} (1996), 1--59.
\bibitem{KahnEFL} J.~Kahn, Coloring nearly-disjoint hypergraphs with $n+o(n)$ colors, \emph{J. Combin. Theory Ser. A} \textbf{59} (1992), 31--39.
\bibitem{EFL} D.~Y.~Kang, T.~Kelly, D.~K\"uhn, A.~Methuku, and D.~Osthus, A proof of the Erd\H{o}s--Faber--Lov\'asz conjecture, \emph{Ann. of Math.} \textbf{198} (2023), 537--618.
\bibitem{KKKMO} D.~Y.~Kang, T.~Kelly, D.~K\"uhn, A.~Methuku, and D.~Osthus, Solution to a problem of Erd\H{o}s on the chromatic index of hypergraphs with bounded codegree, \emph{Proc. Lond. Math. Soc.} \textbf{129} (2024), no.~6, e70011.
\bibitem{KKO} T.~Kelly, D.~K\"uhn, and D.~Osthus, A special case of Vu's conjecture: colouring nearly disjoint graphs of bounded maximum degree, \emph{Combin. Probab. Comput.} \textbf{33} (2024), 179--195.
\bibitem{Kim} J.~H.~Kim, On Brooks' theorem for sparse graphs, \emph{Combin. Probab. Comput.} \textbf{4} (1995), 97--132.
\bibitem{Mahdian} M.~Mahdian, The strong chromatic index of $C_4$-free graphs, \emph{Random Structures Algorithms} \textbf{17} (2000), 357--375.
\bibitem{Molloy} M.~Molloy, The list chromatic number of graphs with small clique number, \emph{J. Combin. Theory Ser. B} \textbf{134} (2019), 264--284.
\bibitem{MolloyReed} M.~Molloy and B.~Reed, \emph{Graph Colouring and the Probabilistic Method}, Algorithms and Combinatorics, vol.~23, Springer, 2002.
\bibitem{Shearer} J.~B.~Shearer, A note on the independence number of triangle-free graphs, \emph{Discrete Math.} \textbf{46} (1983), 83--87.
\bibitem{Vu} V.~H.~Vu, A general upper bound on the list chromatic number of locally sparse graphs, \emph{Combin. Probab. Comput.} \textbf{11} (2002), 103--111.

\end{thebibliography}
\end{document}